\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1.04in,headheight=16pt,headsep=17pt,footskip=31pt]{geometry}
\usepackage{xcolor,fancyhdr,enumitem}
\usepackage[bookmarksnumbered,unicode,pdfencoding=auto]{hyperref}
\definecolor{ink}{HTML}{172D40}
\definecolor{teal}{HTML}{005C59}
\definecolor{slate}{HTML}{45596B}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,
 pdftitle={A relative Schanuel theorem over fields of periods},
 pdfauthor={Christopher D. Long; Antoine-Auguste Le Blanc},
 pdfkeywords={Schanuel's conjecture, periods, exponential algebraic closure, algebraic independence}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{definition}
\newtheorem{rem}[thm]{Remark}
\setlist{leftmargin=1.6em,topsep=.35em,itemsep=.3em,parsep=0pt}
\allowdisplaybreaks[2]
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}\newcommand{\G}{\mathbb G}
\newcommand{\A}{\mathbb A}\newcommand{\kbar}{\overline{\mathbb Q}}
\newcommand{\Fa}{F_{\rm ab}}\newcommand{\Fo}{F_{\rm one}}
\newcommand{\calL}{\mathcal L}
\newcommand{\om}{\omega}
\newcommand{\M}{\mathsf M}
\newcommand{\mf}{\mathfrak m}
\newcommand{\T}{\mathcal T}\newcommand{\U}{\mathcal U}
\newcommand{\filt}{\mathcal F}
\DeclareMathOperator{\trdeg}{trdeg}\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Lie}{Lie}\DeclareMathOperator{\acl}{acl}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\codim}{codim}\DeclareMathOperator{\ord}{ord}
\newcommand{\oai}{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1}
\newcommand{\lean}{\oai/lean/OAI/NumberTheory/Transcendence}
\newcommand{\provenance}{\href{\oai/CONTENTS.md\#family-382}{Family 382}}
\title{\vspace{-1.5em}\bfseries\color{ink}A relative Schanuel theorem\\over fields of periods}
\author{Christopher D. Long \and Antoine-Auguste Le Blanc\thanks{Le Blanc cryptographic author identifier\newline
\texttt{b604812530b3535b23d6dbb0f5abe32d1ed1a9de35fb4f7d04d62cff08ea19c8}}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $F$ be the algebraic closure of the field generated by abelian
periods and all multiple zeta values. We prove that the forms
$dz-d(e^z)/e^z$ in the field differentials of $\mathbb C$ over $F$
have rank equal to the rational rank of the arguments modulo
$2\pi i\,\mathbb Q$. On including all periods of $1$-motives in $F$,
one must instead take the rank modulo logarithms of nonzero algebraic
numbers. The proof combines the comparison estimates and transcendence
theorems in OpenAI's December 2026 preprints with a calculation of the
common logarithms of the fixed and moving paths. Over the field of all
ordinary periods, we prove that a tuple of exponentials has transcendence
degree equal to its multiplicative rank modulo algebraic numbers whenever
the arguments are algebraic over the periods and those exponentials.
In particular $e$ is transcendental over the field of ordinary periods.
We also obtain exponential algebraic independence of the two Gamma values
at $1/5$ and $2/5$ together with all odd zeta values of weight at least three.
\end{abstract}

\section{The relative rank}\label{sec:rank}
Let $k=\kbar\subset\C$, $\tau=2\pi i$, and $\acl$ denote algebraic closure inside $\C$.
By a period of a realization we mean an entry of its comparison
matrix in algebraic de Rham and rational Betti bases. Inverting a comparison matrix
does not change its field. Let $\mathcal Z$ be the set of convergent multiple zeta
values. Put
\begin{align*}
 \Fa &= \acl\, k\big(\text{periods of }H^1(A),\ A/k\text{ abelian},\ \mathcal Z,\ \tau\big),\\
 \Fo &= \acl\, k\big(\text{periods of Deligne }1\text{-motives over }k,\ \mathcal Z\big),\\
 \calL&=\{\ell\in\C:\exp(\ell)\in k^\times\}.
\end{align*}
All branches are allowed. The space $\calL$ is rational linear, contains $\Q\tau$,
and lies in $\Fo$ by relative homology of the multiplicative group. Write
$r_D(z)=\dim_\Q\langle z_1+D,\ldots,z_s+D\rangle$ in $\C/D$. We use
\emph{field} differentials. In $\Omega^1_{\C/F}$ put
\[
                  \om_F(z)=dz-\frac{d(\exp z)}{\exp z}.
\]
The map is additive and hence $\Q$-linear. Its two terms need not agree.
For example, $\om_F(1)=-de/e$.

\begin{thm}[Relative rank]\label{thm:rank}
Assume the external results specified in Section~\ref{sec:inputs}.
For $(F,D)=(\Fa,\Q\tau)$ or $(\Fo,\calL)$ and every finite complex tuple $z$,
\begin{equation}\label{eq:rank}
 \trdeg_F F(z,\exp z)\ \ge\
 \dim_\C\langle\om_F(z_1),\ldots,\om_F(z_s)\rangle
 \ =\ r_D(z).
\end{equation}
\end{thm}

Thus for $a_i\in\Fo$ with $\exp(a_i)$ multiplicatively independent
modulo $k^\times$, their exponentials are algebraically independent over
$\Fo$. Hermite--Lindemann \cite[Theorem~1.1]{BW} supplies this for any nonzero
algebraic argument. For $a_i\in\Fa$, rational independence with $\tau$
suffices. An example of algebraic independence over $k$ is
\begin{equation}\label{eq:sample}
 e,\quad \pi,\quad\Gamma(1/5),\quad\Gamma(2/5),\quad
 \zeta(3),\ \zeta(5),\ \ldots,\quad \log 2,\ \log 3,\ \log 5,\ \ldots
\end{equation}
with distinct primes in the logarithms. Independence of an infinite
family means independence of each finite subfamily.

\paragraph{Two results over all ordinary periods.}
Let $F_{\rm KZ}$ be the algebraic closure in $\C$ of the fraction field
of the Kontsevich--Zagier period ring \cite{KZ}. This larger field
contains $\Fo$. In Section~\ref{sec:kz} we prove the following assertions.
They use the comparison estimates and period orbit bound of \cite{M}
and, for the second assertion, the Kummer image lemma of \cite{S}
and the differential theorem of Ax \cite{Ax}. Neither assertion uses
the absolute differential independence theorem.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $z\in\C$, $\om_{F_{\rm KZ}}(z)=0$ if and only if $z\in\calL$.
\item If $z$ is a finite tuple algebraic over $F_{\rm KZ}(\exp z)$, then
\[
   \trdeg_{F_{\rm KZ}} F_{\rm KZ}(\exp z)
   =\dim_\C\langle\om_{F_{\rm KZ}}(z_i)\rangle=r_{\calL}(z).
\]
\end{enumerate}
For example, exponentials of rationally independent algebraic numbers
are jointly algebraically independent over $F_{\rm KZ}$, by
Hermite--Lindemann. In particular $e$ is transcendental over the field
of ordinary periods, as predicted in \cite[Proposition 12.1.4]{FJ}
under the exponential period conjecture. We do not assume that
conjecture. For the full rank formula over $F_{\rm KZ}$ with arbitrary
complex arguments, Corollary~\ref{cor:kz} uses a further fixed dimension
bound. Section~\ref{sec:bridge} explains the deduction of this
bound from OpenAI's public fixed comparison, with the translation
of the cochain models made explicit.

\paragraph{Inputs and contribution.}
We use the December 11 repository editions of the preprints in
\provenance, released by OpenAI on December 12, 2026 \cite{OAI}. Our assertions
are deductions from the specified results, whose proofs we do not
recheck here. A fixed comparison controls algebraic relations among
the entries of a period matrix $P$. The absolute Schanuel theorem
controls the rank of the exponential differentials. Neither rank
alone computes the intersection between the span of these forms
and that of $dP$. We compute this intersection by varying paths while retaining
the fixed matrix. For example, after adjoining all exponentially
algebraic numbers to $k$, the usual weight calculation for Gamma
values changes. The column of $\pi$ disappears. We prove that
\emph{only} that direction disappears and that the odd zeta values
remain independent (Theorem~\ref{thm:packet}). The fixed relations
over $k$ already follow from the public results.
Section~\ref{sec:prior} compares this approach with earlier
conjectures and a more general formulation in the released sources.

\paragraph{Idea.}
Fix a constant system with arithmetic group of dimension $h$.
With $s$ moving paths we seek rank $h+s$. On an approximating component,
the actual group can have dimension $h+s-c$. We only need $c$ equations
that are independent on the ambient discrepancy germ. The absolute differential
theorem gives this independence once the common constant logarithms have
been included. Correcting jets by these equations bounds the number of
conditions at order $j$ by a polynomial of degree $\rho-c$, where $\rho$
is the rank being estimated. Thus the same $c$ occurs on both sides.
We do not need to identify a scheme-theoretic intersection with the entire
group or bound its multiplicity.

\section{External inputs and constant systems}\label{sec:inputs}
We distinguish the arithmetic estimates from the hypotheses on the periods.
This also gives versions of the argument with fewer inputs.

\subsection{The arithmetic estimates}
The arithmetic ingredients come from \cite{M,S}. The results
on states in \cite{M} draw on \cite{Ad,AT}. We use the following
statements in their stated settings.
Our scale $K$ is the integer denoted by $k$ in \cite[\S4]{M}, after
the rescaling in its construction of the fine sheet. For fixed auxiliary dimensions,
we call rational coordinates \emph{small} when their numerators and denominators
are bounded by $K^{o(1)}$. Logarithmic height alone would give a weaker property.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For a smooth affine irreducible $k$-variety with a generic complex point $x$,
a distinguished regular function transcendental at $x$, and fixed local markings,
we use \cite[\S4, Lemmas 4.1--4.2]{M}, as summarized in \cite[\S4]{S}.
The fine sheets approach $x$ by $o(e^{-CK})$ for every $C>0$.
There are $0<\gamma,\alpha_0<1$ fixed before further fixed spreadings.
A bounded-degree polynomial over a fixed number field with logarithmic
coefficient heights $K^{o(1)}$ has value zero or modulus at least
$\exp(-K^\gamma)$ throughout a fine sheet, for sufficiently large $K$.
We keep the coarse sheet and the path joining the two sheets in the
same local marking, as required for the actual orbit estimate.
After a fixed spreading, lift both sheets and this path and take the
smooth geometrically integral component $Z/E$ containing the lifts.
The field $E$ contains the fixed data and $i$, and has degree
$K^{o(1)}$ over $\Q$. For a connected finite \'etale
marking cover of degree $D'$ there are packets of embeddings of a single
closed point on the prescribed lifts with
\[
                 (1+H+\log K)/\delta\le D'K^{\alpha_0}.
\]
Here $H$ is the height on the fixed spreading and $\delta$ the least fraction of
embeddings in a packet, measured against the absolute degree. The distinguished
function restricts to a submersion on the sheet.
\item We assume the comparison of transverse filtrations, the actual orbit
estimate, the flag calculus and the mean order bound
\cite[\S5.1, Theorems 5.2, 5.5, 6.1 and Proposition 7.1]{M},
with the notion of compatible presentation of \cite[\S8.1]{M}.
We spell out the lattice, flag, packet and uniformity conditions when applying
them in Sections~\ref{sec:jets}--\ref{sec:mean}. In particular, the constant
$\eta_0(\beta_+)>0$ in the order bound is available before the degree and
jet order are chosen.
\item We use the Kummer image lemma \cite[Lemma 3.1]{S} and the
absolute differential independence theorem \cite[Theorem 1.5]{S}. The latter says
that the absolute $\om_k$-rank of a tuple equals its rational rank.
Characteristic zero identifies the differential spaces over $\Q$ and $k$.
For the single endpoint in Corollary~\ref{cor:single} neither of
the two assertions in (iii) is needed.
\end{enumerate}

\subsection{The two choices of constants}\label{sec:constant}
Write $V$ for a finite constant system containing the Tate line $\Q(1)$
and let $P$ be its Betti-to-de Rham matrix, with $\tau$ as this Tate block.
We require compatible presentations of the representations used below.
Pass to a number field over which the dyadic image has connected Zariski
closure $G_{\Q_2}$, with $G$ a rational group in Betti coordinates.
Every further finite extension preserves this closure.
We use two properties, with $h=\dim G$,
\begin{equation}\label{eq:upper}
  \trdeg_k k(P)\le h,\qquad
  \text{the mixed Hodge action on } V \text{ factors through }G_\C.
\end{equation}
The second means that the Mumford--Tate group of the Betti mixed Hodge
structure lies in $G$. For the argument it suffices that the simultaneous
Deligne bigrading acts through $G_\C$.

For the abelian part use $H_1(A)$ for a product $A$ of abelian varieties.
Duality and an algebraic polarization supply the requisite presentations.
We use the dyadic assertion in \cite[Theorem 1.1]{MT}, or just the classical CM case
\cite{Po,Yu} if all varieties have CM. The upper bound is Deligne's
\cite[Corollary 6.4]{De}. We include the Tate line explicitly, which a
polarization already supplies when $A$ has positive dimension.

For the larger choice use finite sums of $1$-motives, including any required
Kummer extensions. The dyadic assertion is the theorem for $1$-motives of
\cite[Theorem 1.2]{MT}, using Jossen's reduction \cite[Theorem~1]{Jo}.
For the upper bound, Andr\'e \cite[Theorem 1.2.1]{An} identifies the motivic
group over $k$ with the Mumford--Tate group. The comparison belongs to an
isomorphism torsor over $k$ of that dimension. To see the required presentation,
one may work throughout with relative $H_1(C,D)$ of smooth affine curves
and reduced finite sets. The diagram of these pairs generates $1$-motives
up to isogeny, with the three realizations compatible
\cite[Theorem 4.5, Lemma 5.7 and Corollary 5.9 in the linked version]{AB}.
Indeed every object of a diagram category over $\Q$ is a subquotient of a finite
sum of diagram objects. In fact the rational diagram category is the category of
finite-dimensional comodules of the coefficient coalgebra.
The coaction embeds any given comodule into a finite sum of copies
of that coalgebra. Its finitely many coefficients are contained in
a sum of coefficient spaces of finitely many diagram objects.
Each such space is the image of a sum of copies of its object,
using the matrix coefficient maps with one argument fixed.
This gives the asserted subquotient. One can first choose the
pairs over $k$ to contain the desired Betti--de Rham entries,
then use the full pair systems over a common number field.
This does not require descent of a separately chosen subspace
of Betti cohomology to an arithmetic subsystem.
The matrix entries of each subquotient are obtained by rational and
algebraic changes of bases and passage to a subquotient. Thus these pairs
suffice to contain any finite set of constants. Their duals are relative
cohomology groups as required in \cite{M}. Conversely, dualizing a finite
curve system is allowed by the exterior-power formula for the dual and
the Tate determinant after splitting the finite data. This determinant is
Tate by the weight filtration and the polarization of the Jacobian.

For the multiple zeta values use a finite $V_N$ of \cite[\S\S2--4]{Z}.
Its matrix coefficients generate the required values over $k$.
We use the comparison torsor of \cite[\S2]{Z}, the compatible path
presentation of \cite[\S3]{Z} and the density in
\cite[Proposition~4.2]{Z}. It is harmless for this finite system to contain additional
coefficients. Its group $H_N$ has quotient $\G_m$ acting on $\Q(1)$ by
$\chi$, and unipotent radical $U$ on whose abelianization only $\chi^j$,
$j\ge3$ odd, occur. The Hodge action factors through $H_N$ by realization.
The two matrix fields have the common transcendental element $\tau$.

\begin{lem}\label{lem:fiber}
For either choice of geometric part with group $G_0$, the joint constant
group with $V_N$ is $G_0\times_{\G_m} H_N$. It satisfies \eqref{eq:upper}.
For the abelian choice, adjoining any independent algebraic logarithms
modulo $\Q\tau$ adds precisely their number to the group dimension.
\end{lem}
\begin{proof}
The connected arithmetic image projects onto both groups. The two
projections have a common quotient obtained by dividing each group by
the image of the kernel of the other projection. This quotient maps to
the shared Tate torus. Its unipotent radical is the image of the
unipotent radical of either factor, since a quotient of a reductive
group is reductive. In the $1$-motive representation the radical acts
trivially on the graded pieces of weights $0,-1,-2$, whose group is
reductive. Its Lie algebra has only weights $-1,-2$ under a lift of
the weight cocharacter, by embedding it in the strictly weight-lowering
endomorphisms. On the mixed Tate side the corresponding weights in the
abelianization are $-2j\le-6$. Both actions on the common abelianization
agree, since the torus there acts through the common Tate character,
on which the cocharacter acts by $t^{-2}$. Hence the radical of the
quotient has zero abelianization and is trivial. The common quotient
is exactly $\G_m$, as it is a quotient of the Tate torus with a
retraction to that torus. This gives the fiber product by the subdirect
product description. The Hodge actions agree on the Tate line. Adding
the two torsor upper bounds and subtracting one for $\tau$ gives
\eqref{eq:upper}.

For the abelian choice the geometric factor is reductive. The radical
of the joint group has no quotient of character $\chi$ in its
abelianization. The same argument with the Kummer group of independent
algebraic logarithms, whose translations have character $\chi$, gives
the last assertion. Here an algebraic logarithm means a logarithm of a
nonzero algebraic number.
\end{proof}

\section{The common logarithms}\label{sec:common}
Use the group $\M_j=\G_m\ltimes\G_a^j$ with multiplication
\[
 (a,b)(a',b')=(aa',b+ab').
\]
For paths from $1$ to $Y_i\ne0,1$ with local logarithms $\ell_i$, use the
positive loop and path in $H_1(\G_m,\{1,Y_i\})$. The matrix and the connection
in integration and boundary coordinates are
\begin{equation}\label{eq:kum}
 C_i=\begin{pmatrix}\tau&\ell_i\\0&1\end{pmatrix},\qquad
 \nabla=d+\begin{pmatrix}0&-dY_i/Y_i\\0&0\end{pmatrix}.
\end{equation}
Thus $\nabla C_i=0$. Always keep an extra Tate line. By \cite[Lemma 3.1]{S},
on a smooth geometrically integral component over a number field with
these marked functions, the dyadic image has rational closure cut out by
\begin{equation}\label{eq:Kumimage}
  \lambda b=r_\lambda(a-1),\qquad
  Y^\lambda\text{ a root of unity in the function field},\qquad
  r_\lambda=\lambda\ell/\tau\in\Q .
\end{equation}
Here $\lambda$ ranges over integral rows and the logarithms are taken
on the connected marked chart in the component. Constant functions are allowed. The description
persists under finite extensions and dominant finite covers.

\subsection{A finite choice before taking the sheets}
Start with a finite constant system $V_*$ as in Section~\ref{sec:constant}.
For $\Fo$ allow enlargements by finitely many paths to
$\alpha=(\alpha_1,\dots,\alpha_r)\in(k^\times)^r$, multiplicatively independent
modulo roots of unity. Denote their logarithms by $u=(u_1,\dots,u_r)$.
Write $G_\alpha$ for the resulting connected constant group, including $V_*$.
It maps onto $\M_r$ by \eqref{eq:Kumimage} and onto the original group.

\begin{lem}[Finite choice of logarithms]\label{lem:min}
One can choose $\alpha$ so that every further finite list of constant
Kummer paths has joint image with the chosen constant system equal to
the fiber product over $\M_r$ of $G_\alpha$ and the Kummer image of the
combined list. For the abelian choice without $1$-motive extensions one
can take $r=0$.
\end{lem}
\begin{proof}
Minimize the nonnegative integer $\dim G_\alpha-(1+r)$ over all such
finite lists, including the empty one. A minimum is attained by
well-ordering. Write $h=\dim G_\alpha$. Given an additional list, select
$b$ entries extending $\alpha$ to a basis modulo torsion of the rational
span of the endpoints. For this extended independent list minimality
gives dimension at least $h+b$. The group lies in
$G_\alpha\times_{\M_r}\M_{r+b}$, an irreducible variety of dimension
$h+b$ since it is an affine-space bundle over $G_\alpha$. Hence it is the
whole product. For a dependent entry an integral multiple of its logarithm
is an integral combination of the selected logarithms plus a rational
multiple of $\tau$. Equation \eqref{eq:Kumimage} determines its translation
uniquely. This proves the claim for the full list. The last assertion is
Lemma~\ref{lem:fiber}.
\end{proof}

In the abelian case the extra constant paths used to test the assertion
are auxiliary. They are not adjoined to $\Fa$. In the other case the
initial finite choice belongs to $\Fo$ and is kept for the rest of the
proof. In either case let $V,P,G,h$ now include this choice. Write
$\pi_r:G\to\M_r$ for the projection, which is the Tate character if $r=0$.

\paragraph{Which paths minimize the dimension?}
There is a canonical answer when all the fixed systems just considered
satisfy the upper bound \eqref{eq:upper}. Let $P_*$ be the starting
matrix and put $K_*=k(P_*)$. In $\calL/\Q\tau$ set
\[
 D_*=(\calL\cap\acl K_*)/\Q\tau .
\]
For a finite-dimensional subspace $W$ with lifted basis $u$, let
$j(W)=\dim G_{P_*,u}$. By \cite[Theorem 7.3]{M} and the upper bound,
this is the transcendence degree of $K_*(u)$ over $k$. We claim
\begin{equation}\label{eq:minidentity}
 j(W)-(1+\dim W)=j(0)-1-\dim(W\cap D_*).
\end{equation}
Indeed the kernel $T$ over $G_{P_*}$ is a rational vector subgroup of
the translations since the Tate line is fixed. The cocycle for an
integral row $\lambda$ of paths is the sum with those coefficients,
as one sees on the compatible roots. The kernel for the projected
system $P_*,\lambda u$ is therefore $\lambda T$. Applying the fixed
dimension equality also to that system, we have
$\lambda T=0$ exactly when $\lambda u\in\acl K_*$. Clearing
denominators gives this test for rational rows. Hence restriction
$W\to T^\vee$ is onto with kernel $W\cap D_*$. This proves
\eqref{eq:minidentity}. Its left side is nonnegative, so
$\dim D_*\le j(0)-1$. The minimizers are precisely the $W$ containing
$D_*$. The least one leaves the algebraic closure of $K_*$ unchanged.
The existence proof of Lemma~\ref{lem:min} is useful even when the
fixed dimension equality is unavailable.

\subsection{The moving component}
Let $Y=(Y_1,\ldots,Y_s)$ be regular units, different from $1$, on a smooth
geometrically integral variety $Z/E$ as above, with all constant data defined
over $E$. Let $H$ be the group in \eqref{eq:Kumimage} for the combined
list $(\alpha,Y)$, using $(u,\ell)$ as logarithms.
Let $c$ be the rank of its lattice of torsion relations. Because $\alpha$
is independent, the map from this lattice to the last $s$ coordinates is
injective. In particular $c\le s$ and the group projects onto $\M_r$.

\begin{prop}[Arithmetic image on a component]\label{prop:joint}
In the common marking the joint closure for $V$ and the $r+s$ paths is
the base change to $\Q_2$ of the connected rational group
\begin{equation}\label{eq:J}
                J=G\times_{\M_r}H,\qquad \dim J=h+s-c .
\end{equation}
The Hodge action on every fiber of the marked chart lies in $J_\C$.
\end{prop}
\begin{proof}
The claimed product is an upper bound. For fixed $g\in G$, the additional
translations satisfy $c$ independent affine equations in $s$ variables, so
the product is irreducible of the stated dimension. The projection of the
arithmetic fundamental group onto the constant Galois group is surjective.

Consider the lattice
\[
 L_0=\{\nu\in\Z^s:Y^\nu\text{ is constant on }Z_{\overline E}\}.
\]
It is saturated, since a function with a constant nonzero power is constant.
A constant monomial already lies in $E^\times$ by geometric integrality.
Choose a unimodular change of the $s$ translation coordinates with a basis
of $L_0$ as its first $v=\rk L_0$ rows. Such a row changes logarithms by
the same integral combination. An endpoint equal to $1$ in these new
coordinates means just a marked integral multiple of the loop, contributing
no new variable. This is a change of coordinates on the representation.

On the first $v$ coordinates and $V$ the joint closure is exactly the
one described by Lemma~\ref{lem:min}. Indeed the Kummer cocycle of the
monomial is the corresponding sum of cocycles, as seen on its marked
$2^a$-th roots for every $a$. There are exactly $c$ relations on this
list including $\alpha$, since any torsion relation gives a constant
monomial of the $Y_i$. Thus this projection has dimension $h+v-c$.

The geometric fundamental group fixes $V$, the common loop and the
constant rows. Its translations have dimension $s-v$ in the closure.
For detail, on a normal projective model of $Z_{\overline E}$ take
the vectors $(\ord_D Y_i)_i$ for prime divisors $D$. Their common rational
annihilator is $L_0\otimes\Q$, since a function with zero divisor is
constant on this model. At a general complex point of each relevant
divisor a small loop in the open variety gives precisely that winding
vector. The point can be chosen smooth on the model and the divisor and
away from all other boundary divisors. A connecting path to the marking
does not change a winding number. By finite comparison on the power
covers these vectors occur in the geometric dyadic image. Their span
gives the stated dimension. Adding the two dimensions proves \eqref{eq:J}.

For Hodge stability, a torsion relation gives the sum of marked paths
with coefficients $\lambda$ minus $r_\lambda$ times the loop in the
extension with one common Tate line. It is a rational lift of type $(0,0)$.
Indeed its integral is zero by \eqref{eq:kum}, so it lies in $F^0$, and
rationality gives the conjugate condition. Equivalently one can take the
pushout of the direct sum of loop lines by addition. The Hodge action
fixes this lift, giving \eqref{eq:Kumimage}. The action on $V$ lies in
$G$ by \eqref{eq:upper}, and the actions agree on the repeated Kummer
blocks. This proves the assertion at every point of the chart.
\end{proof}

\begin{rem}\label{rem:criterion}
The proof for $\Fo$ up to this point works with any collection of constant
systems closed under finite direct sums and adjoining algebraic Kummer
paths. It requires compatible presentations for the duals used in the
polynomial modules, rational connected dyadic groups after finite extension,
and \eqref{eq:upper} for every such sum. The minimization avoids a
classification of the weight $-2$ quotient of an arbitrary constant group.
\end{rem}

\section{The discrepancy and the test representation}\label{sec:test}
The empty tuple is immediate. Otherwise it suffices to prove independence
for $s\ge1$ when the $z_i$ are independent modulo $D$, since $\om_F$
kills $D$ in both cases. We first work over the field
of a finite $P$ as chosen above. Set $y_i=\exp z_i$. Then
\begin{equation}\label{eq:lin}
              \tau,u_1,\ldots,u_r,z_1,\ldots,z_s
                       \quad\text{are independent over }\Q .
\end{equation}
For $r=0$ in the abelian case this holds by choice of the tuple.
For the larger field it follows from $u_i\in\calL$ and the independence
of $\alpha$ modulo torsion. No $y_i$ is $1$.

\subsection{Algebraic coordinates and local comparison}
Take a smooth affine open $W$ of the $k$-locus of
$x=(P,\tau,u,z,y)$. Use coordinates $(X,t,U,Z',Y)$ for these entries,
retaining redundant coordinates so the Tate and Kummer blocks agree
identically. Shrink over $k$ so $X$ is invertible, $t,Y_i,Y_i-1$ are units,
and fixed local \'etale coordinates exist. This retains $x$ by genericity.
Choose a closed affine embedding including the displayed coordinates,
in particular the distinguished function $t$ of Section~\ref{sec:inputs}(i).
On a simply connected chart about $x$ take $\ell_i=\log Y_i$ with
$\ell_i(x)=z_i$. In $\GL(V)\times\M_{r+s}$ write
\[
 C=(P,(\tau,u,\ell)),\qquad
 \sigma=(X,(t,U,Z')),\qquad \Phi=C^{-1}\sigma .
\]
Here $C$ uses the actual constant comparison and horizontal paths, whereas
$\sigma$ is the algebraic frame. In particular $\Phi(x)=1$. For a nearby
point $p$ use the germ $\Phi_p(w)=\Phi(p)^{-1}\Phi(w)$. Its coordinates are
\begin{equation}\label{eq:phi}
 X(p)^{-1}X(w),\quad
 \frac{t(w)}{t(p)},\quad
 \frac{U(w)-U(p)}{t(p)},\quad
 \frac{Z'(w)-Z'(p)-\ell(w)+\ell(p)}{t(p)} .
\end{equation}
The rank on $W$ is therefore
\[
                  \rho=\rk(dX,dt,dU,dZ'-dY/Y).
\]
This is the rank of a matrix of algebraic one-forms. Shrink once more
so it is constant. At $x$, evaluation on tangents to $W$ is equivalent
to evaluation on restrictions of field derivations of $\C/k$, by
separability and extension along a transcendence basis. Hence
\begin{equation}\label{eq:rankbounds}
 \rk(dt,dU,dZ'-dY/Y)=1+r+s,\qquad
 \rho\le \trdeg_k k(P)+s\le h+s .
\end{equation}
The first equality uses \eqref{eq:lin}, the absolute theorem
\cite[Theorem 1.5]{S}, $\exp u_i=\alpha_i\in k^\times$ and $\exp\tau=1$.
It holds throughout a smaller open. The inequality uses the fact that
$t,U$ are already entries of $X$. Our goal is $\rho\ge h+s$.

\subsection{Order of choices}
Take the scales and $\alpha_0,\gamma$ of Section~\ref{sec:inputs}(i).
Fix
\[
 \alpha_0<\alpha_*<1,\qquad
 \max\{\gamma,7/10,(1+\alpha_*)/2\}<\beta_-<\beta_+<1 .
\]
These choices fix $\eta_0(\beta_+)$ independently of the system ranks,
by \cite[Theorem~5.2 and the paragraph \emph{Common choices} after
Theorem~5.5]{M}. Only now take the polynomial degree $d\ge1$ and
jet cutoff $n\ge1$. For these fixed values take a common fixed spreading
for the transverse
flag below and the Hodge comparison needed for the orbit estimate,
including any twists, lattices and field enlargements. A spreading here
allows shrinking, a fixed finite \'etale cover with chosen lift, and a
fixed number field. Only then take the component $Z/E$ and its arithmetic
image $\Gamma$ on all the systems. Proposition~\ref{prop:joint} applies
to the pullbacks of the functions $Y_i$ and to the fixed system.
The group $J$, the integer $c$ and the lattice of relations may depend on
the scale. A further varying cover recording finite markings will be
used only for returns. Its smaller arithmetic image never replaces $\Gamma$.

\subsection{Polynomials and the actual orbit}\label{sec:polys}
Use polynomials $A_d$ of total degree at most $d$ on
$\Mat(V)\times\A^{1+r+s}$ in the matrix and affine-group entries,
with action $R(g)f(B)=f(g^{-1}B)$, using affine-group multiplication
on the last factor. The action preserves degree. The linearized space
of degree at most one consists of copies of $V^\vee$, the line for
the coordinate $a$ and the span of $1,b_1,\dots,b_{r+s}$. The last
span is obtained from the dual path systems by identifying the
boundary covectors with $1$, since $b_i$ transforms by
$a_g^{-1}(b_i-b_{g,i})$. The boundary maps agree in all three
realizations. Each path system has determinant $\Q(1)$ by its boundary
sequence, so homology and cohomology are both allowed by
\cite[\S3.3]{S}. The coordinate $a$ is a copy of $\Q(-1)$.
Homogenizing with $1$ gives $A_d$ as a symmetric power. In these bases
the induced comparison is $R(C)$, by inverse transpose on dual factors.
These operations and auxiliary direct sums have compatible presentations
in the sense of \cite[\S8.1]{M}.
In particular $V_N$ and its dual use the Tate determinant construction
of \cite[\S3]{Z}. There is a fixed integer $C_V\ge1$ such that all
absolute weights and Hodge indices on $A_d$ are at most $C_Vd$.
Use integral lattices with the corresponding dyadic completions, taking
saturated intersections and then quotients. Fixed commensurability
changes can be included in the spreading.

Let $e_0$ be evaluation at identity, in the dual lattice after a fixed
clearing if necessary. Write
\[
 I_d=\{f\in A_d:f|_J=0\},\qquad Q_d=A_d/I_d,\qquad q=\dim Q_d .
\]
The restriction of the coordinate functions generates the function
field of $J$. A transcendence basis among them gives
\begin{equation}\label{eq:poly}
               q\ge \binom{d+h+s-c}{h+s-c}.
\end{equation}
Left translation by $J$ stabilizes $I_d$. By Proposition~\ref{prop:joint}
it is a rational sub-mixed Hodge structure on the marked sheet, since
the simultaneous bigrading acts by such translations. It is also
$\Gamma$-stable over $\Q_2$.

Apply \cite[Theorem 6.1]{M} to $A_d^\vee$ with vector $e_0$, using the
Hodge comparison for a Tate twist of $A_d$ with nonnegative Hodge
indices. The twist is used for this comparison only. Under a choice of
Tate basis its arithmetic scalar is a dyadic unit. Up to fixed clearing,
$e_0R(g)$ evaluates at $g^{-1}$, and inversion permutes $\Gamma$.
By density the annihilator of the translates over $\Q_2$ is
$I_d\otimes\Q_2$. Thus the theorem and elimination by minors give
a small rational basis of $I_d$. The orbit lattice has index
$K^{o(1)}$ in $L_{Q_d}^\vee\otimes\Z_2$, because this dual is exactly
the intersection of the rational dyadic orbit span with the integral
dual lattice. Saturation before reduction is essential here.

\section{A bound for the corrected jets}\label{sec:jets}
Let $\T$ be the monomials of degree $<n$ in the fixed \'etale coordinates
on $W$, including $1$. The ambient system and the rational chain are
\begin{equation}\label{eq:chain}
 \U=A_d\oplus A_d^{\T},\qquad
 B_0=I_d\oplus I_d^{\T}\ \subset\ B_1=A_d\oplus I_d^{\T}
 \ \subset\ \U_B .
\end{equation}
The quotient $B_1/B_0$ is $Q_d$. The ambient system is fixed before
choosing a component. The chain may vary.

\subsection{The algebraic flag}
In the de Rham frame $R(\sigma)$ pair a section with the varying row
\[
     (f,(f_T))\longmapsto f(1)+\sum_{T\in\T}T(w)f_T(1).
\]
At $p$, take $\filt^j(p)$ to consist of vectors whose local horizontal
extension pairs to order at least $j$ at $p$, for $1\le j\le n$.
Complete by the whole space for $j\le0$ and zero for $j>n$.
The rows are the dual covariant derivatives of the given algebraic
row through order $j-1$, in local coordinates. All scalar jets of
order $<j$ occur, by using constants in the auxiliary polynomials.
Indeed translating the coordinates by their values at $p$ preserves
the degree bound. Thus the kernels are subbundles. When a section of
$\filt^j$ pairs to zero with a row of order below $j-1$, differentiation
of that equality, using vanishing against the differentiated row,
puts its covariant derivative in $\filt^{j-1}$. This is transversality.

Horizontal transport in the indicated frame is
\[
 R\bigl(\sigma(w)^{-1}C(w)C(p)^{-1}\sigma(p)\bigr)
                 =R\bigl(\Phi(w)^{-1}\Phi(p)\bigr).
\]
The inverse in $R$ gives the following test in frame coordinates,
with $\mf_p$ the analytic maximal ideal of $W$,
\begin{equation}\label{eq:test}
       f(\Phi_p(w))+\sum_{T\in\T}T(w)f_T(\Phi_p(w))\in\mf_p^j .
\end{equation}
This is the auxiliary construction of \cite[\S5]{S}. Here $\filt^j(p)$ denotes
the subspace in the original de Rham trivialization and \eqref{eq:test}
is its expression in the $\sigma$ frame.
In Betti coordinates replace $R(C(p))^{-1}\filt(p)$ on the \emph{whole}
space by $R(\sigma(p))^{-1}\filt(p)$ before taking intersections or
images. Indeed $R(\sigma(p))^{-1}R(C(p))$ takes the former flag to the
latter and differs from the identity by $o(e^{-CK})$ for every fixed
$C>0$ by
$C(x)=\sigma(x)$, local analyticity and the fine sheet estimate.
Taking the chain first could change intersection ranks.
Intersect the replacement with $B_1$ and project to $Q_d$ to obtain
$(\filt'_p)^j$. Thus \eqref{eq:test} uses $f_T\in I_{d,\C}$ and retains
$f$ modulo $I_{d,\C}$. Evaluation $e_0$ kills $(\filt'_p)^1$ at every
point, since $\Phi_p(p)=1\in J$.

\begin{lem}[Cancellation of the dimension loss]\label{lem:jets}
At all points $p$ of the fine sheet,
\begin{equation}\label{eq:codim}
     \codim_{Q_{d,\C}}(\filt'_p)^j\ \le\
                        \binom{\rho-c+j-1}{\rho-c},\qquad 1\le j\le n.
\end{equation}
\end{lem}
\begin{proof}
Take the smooth local image germ $B=\Phi_p(W,p)$ at the identity.
Its dimension is $\rho$ by constant rank. The projection to the
affine-group coordinates is a submersion by \eqref{eq:rankbounds}.
Choose a basis of the $c$ equations \eqref{eq:Kumimage} for $(\alpha,Y)$
and denote the linear polynomials by $L_1,\dots,L_c$. Their differentials
are independent on $B$, because they are independent in the translation
coordinates. Hence they cut out a smooth germ $B'$ of dimension $\rho-c$.
The space of scalar jets on $B'$ of orders $<j$ has dimension the right
side of \eqref{eq:codim}.

Consider the map from $A_{d,\C}$ to this space. If $f$ belongs to its
kernel, then on $B$ one has
\[
                f\equiv\sum_{a=1}^c h_a L_a\pmod{\mf_{B,1}^j}
\]
with analytic $h_a$, since the equations are part of a local coordinate
system. Pull the multipliers back to $(W,p)$ and expand their negatives
modulo $\mf_p^j$ in the monomials $T$. If the coefficients are $b_{aT}$,
choose $f_T=\sum_a b_{aT}L_a$. They belong to $I_{d,\C}$ since $d\ge1$,
and give \eqref{eq:test}. Thus the \emph{image of the kernel} under the
surjection $A_{d,\C}\to Q_{d,\C}$ lies in $(\filt'_p)^j$.
Projection cannot increase its codimension. This proves the inequality.
The restriction to $B'$ was made on $A_d$ itself. There is no assertion
that every polynomial in $I_d$ vanishes on $B'$.
\end{proof}

\section{Mean order and passage to the field}\label{sec:mean}
We detail the remaining hypotheses in \cite[Proposition 7.1]{M}.
This verification follows the order of \cite[\S6]{S}, with the
constant summand allowed to have non-Tate Hodge types.

\paragraph{Lattices and Hodge structures.}
Equation \eqref{eq:chain} is a small rational chain stable over $\Q_2$,
and its members are sub-mixed Hodge structures on the entire sheet.
By strictness the bound $a_*=C_Vd$ works for $Q_d$. In fixed dimension
small defining equations give small rational intersection bases by
minors. Clearing denominators and using successive extended Euclidean
algorithms on primitive vectors gives small unimodular changes for
the saturated chain. Adapt the induced weight filtrations separately
on its factors and lift the bases. This controls the row and the
lifts without requiring a simultaneous integral splitting of both
filtrations.

In the complex fiber Deligne's functorial bigrading splits the chain
\cite[(1.2.10.1), Lemma~1.2.11 and Theorem~2.3.5]{DII}.
Choose orthonormal bases adapted to it in each summand. The ambient
splitting varies continuously near $x$, so the combined frames and
inverses stay bounded, even as the chain changes. Use also a small
\emph{rational} basis adapted to weights and chain, obtained by minors
on their intersections. Rescale both bases on weight $m$ by the same
factor comparable to $K^{-m/2}$. Since their transition matrices
respect weights, the only entries in a column of weight $m$ have row
weight $m'\le m$ and acquire a factor $O(K^{(m'-m)/2})$. This works
in both directions. In chain order pass to the diagonal blocks and
their inverses, then to the weight-adapted lattice bases on the
factors. These last changes and their inverses remain subpower by
the same weight calculation. This gives the dormant frame bounds
of \cite[\S5.2b and proof of Proposition~7.1]{M}.

\paragraph{Simultaneous frame for the replacement.}
The replacement equations in \eqref{eq:test} are algebraic on the
original $W$ by the covariant derivative description. For fixed $d,n$,
minors testing intersections with the chain have, after clearing fixed
denominators, bounded-degree numerators over a fixed number field with
logarithmic heights $K^{o(1)}$. The gap of Section~\ref{sec:inputs}(i)
applies. Each numerator vanishes everywhere or nowhere on the connected
fine sheet, by continuity and the gap. Pivot to find bases of all
intersections. In each intersection extend a basis of the sum of the
two intersections one step deeper in either filtration, retaining the
added columns. On the graded pieces of the chain these columns give
successive graded bases for the flag. Together they form a simultaneous
frame. Further minors have the same degree and height control in fixed
dimensions. Cramer's rule and the gap bound the matrix and inverse by
$\exp(O(K^\gamma))$, as required since $\gamma<\beta_-$. These height
estimates use the small orbit annihilator, without any bound on the
chosen basis $L_a$ in Lemma~\ref{lem:jets}.

\paragraph{Returns.}
Choose $q$ translates of $e_0$ generating the actual dyadic orbit
lattice, by choosing a basis modulo twice that lattice and applying
Nakayama's lemma. The index is $K^{o(1)}$ by Section~\ref{sec:polys}.
Let $r_0=\dim\U$. Mark its lattice to depth
$m=\lfloor\epsilon\log_2 K\rfloor$ with
$0<\epsilon r_0^2<\alpha_*-\alpha_0$. The connected cover recording
the orbit of the marking has degree at most $2^{mr_0^2}$. Use the
packets of one closed point for the original marking and the translated
markings. Write $g_i\in\Gamma$ for the elements giving these
translates. All images converge uniformly to the chosen lift of $x$.
Taking all extensions of the embeddings when adding finite data
preserves packet masses. The return estimate gives
$(1+H+\log K)/\delta\le K^{\alpha_*}$.
On the full digit range the transport belongs to $\Gamma$ and preserves
the chain, whose saturated lattices give the same subquotient after
reduction at each depth. On each block of $l\le m$ digits the transport
from the original packet to packet $i$ agrees with $g_i$ modulo $2^l$
on that quotient, by the marking. Thus $e_i=e_0R(g_i)$ becomes $e_0$
there. This is the same row killing the first step at all receiving
points. Repeated markings may share a packet. These are precisely
the choices in \cite[Proposition~7.1]{M}, which compares all the
rows and blocks simultaneously.

\paragraph{The contradiction.}
The cited mean order bound now gives points $p$ in the original packets with
\begin{equation}\label{eq:mean}
 \limsup_{K\to\infty}\frac1q\sum_{j=1}^n\dim(\filt'_p)^j
       \le C_*d,\qquad C_*=\frac{3-\eta_0}{2\eta_0}C_V,
       \qquad \eta_0=\eta_0(\beta_+)>0 .
\end{equation}
Write $H_0=h+s$. If $\rho<H_0$, choose an integer $L>2C_*$
and fix $d>2H_0!(H_0+L)^{H_0}$, $n=Ld$. For every component let
$m'=H_0-c$ and $r'=\rho-c$. Then $0\le r'<m'$ and
\[
 2\codim(\filt'_p)^j
 \le 2\binom{r'+j-1}{r'}
 \le 2(H_0+L)^{H_0}d^{r'}
 < \frac{d^{m'}}{m'!}
 \le \binom{d+m'}{m'}\le q .
\]
Here $j\le Ld$ and the strict inequality follows from our single
choice of $d$, independent of $c$. The mean at every point exceeds
$Ld/2$. Letting $K$ tend to infinity with $d,n$ fixed contradicts
\eqref{eq:mean}.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:rank}]
We have $\rho=h+s$. Together with \eqref{eq:rankbounds} this proves
$\trdeg_k k(P)=h$ as well. Modulo the span of $dP$ the $s$ discrepancies
are independent. This quotient of $\Omega^1_{\C/k}$ is
$\Omega^1_{\C/k(P)}$ by the differential sequence for fields.
Passing to an algebraic extension does not change it. Any dependence
modulo all the constants would involve only finitely many differentials
of constants. Their values are algebraic over the entries of a finite
system considered above. This contradicts finite independence. Finally,
the discrepancies belong to the image of the differentials of $F(z,\exp z)$
over $F$, of dimension its transcendence degree after scalar extension.
This proves the inequality and the equality in \eqref{eq:rank}.
\end{proof}

\section{Consequences of the rank formula}\label{sec:single}
\subsection{Why the numerical inequality would suffice}\label{sec:ax}
The next equivalence removes a possible ambiguity about prior results.
A numerical bound over the same field for \emph{all} tuples would
already give the differential conclusion. The proof adapts the differential argument of Ax \cite{Ax} and Kirby
\cite[Theorem 5.1 and proof of Theorem 6.3 around Fact 6.4]{Ki}.
Compare \cite[\S1, Related work]{S} for the case of a strong
extension generated by exponential graphs. We use the
\href{\lean/Schanuel/Ax/Residue.lean\#L202-L215}{released residue lemma}
to allow an arbitrary subfield $F$ and rational subspace $D$.

\begin{prop}[Relative Ax criterion]\label{prop:ax}
Let $F\subset\C$ be any subfield and $D\subset\C$ any rational vector
subspace. The following two conditions are equivalent, each tested on
every tuple $z=(z_1,\ldots,z_n)$ independent modulo $D$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\trdeg_F F(z,\exp z)\ge n$.
\item The forms $\om_F(z_i)$ are linearly independent over $\C$.
\end{enumerate}
If $\om_F$ kills $D$, either condition gives \eqref{eq:rank} for every tuple.
\end{prop}
\begin{proof}
The implication from (b) to (a) follows by counting field differentials.
Assume (a) and take a counterexample to (b) of least length $n$.
Write $y_i=\exp z_i$, $\theta_i=\om_F(z_i)$ and choose a nonzero
relation $\sum b_i\theta_i=0$ normalized so that one coefficient is $1$.
Every relation with one zero coefficient is trivial by minimality.

The differentials of the $z_i,y_i$ span a space of dimension at least
$n$. The $\theta_i$ span a space of dimension below $n$. Consequently
some $dy_j$ lies outside their span, since $dz_i=\theta_i+dy_i/y_i$.
By duality there is an $F$-derivation $\delta$ killing the $\theta_i$
under evaluation with $\delta y_j\ne0$. For any $F$-derivation $E'$,
\[
 \delta\big(\theta_i(E')\big)
   =\theta_i([\delta,E'])+E'\big(\theta_i(\delta)\big)
   =\theta_i([\delta,E']) .
\]
This follows by the quotient rule. Differentiating the relation evaluated
at $E'$ shows that $(\delta b_i)$ is another relation. Its normalized
coordinate has become zero, so every $b_i$ lies in $K=\ker\delta$.

Here $K$ contains $F$ and $y_j$ is transcendental over $K$ in
characteristic zero. The relation holds on all $K$-derivations.
The cited residue lemma gives $m\in\Z^n$ with $m_j\ne0$ and
$\sum b_i m_i=0$. For clarity, work in $K(y_1,\dots,y_n,z_1,\dots,z_n)$.
The relation holds in its K\"ahler differentials over $K$ since
derivations extend in characteristic zero. On a normal projective
model, take a prime divisor where the nonconstant $y_j$ has nonzero
order. At its generic point the exact differentials have residue
zero and $dy_i/y_i$ has residue $\ord(y_i)$. The coefficients $b_i$
are in the constant field $K$, which injects into the residue field,
so the integer orders give the assertion.
Put
$z'_i=z_i-(m_i/m_j)z_j$ for $i\ne j$. These $n-1$ elements are still
independent modulo $D$, but
\[
              \sum_{i\ne j} b_i\om_F(z'_i)=\sum_i b_i\theta_i=0.
\]
Minimality forces $b_i=0$ for $i\ne j$, whence $b_j=0$ by the
integer relation. This is a contradiction. The last assertion follows
by choosing a basis of the tuple modulo $D$.
\end{proof}

This equivalence uses neither a period comparison nor the absolute
Schanuel assertion. In particular the issue in Theorem~\ref{thm:rank}
is the validity of (a) over the indicated fields. An inequality over
$k$ alone does not supply that input.

\subsection{The test with one transcendental endpoint}
There is a direct route to the example that motivated the problem.

\begin{cor}\label{cor:single}
For either finite constant system of Section~\ref{sec:constant},
let $y=e^z$ be transcendental over $k$. Under the comparison and
orbit estimates of Section~\ref{sec:inputs}(i)--(ii) and the stated
constant-system inputs, $\om_{k(P)}(z)\ne0$. In particular $e$ is
transcendental over the period field of the Fermat quintic.
\end{cor}
\begin{proof}
Use $s=1$, no extra constant logarithms, and distinguish the coordinate
$Y$ of value $y$. It is nonconstant on every fine sheet.
The geometric winding argument of Proposition~\ref{prop:joint}
supplies the entire translation line, while the projection to $G$
is onto. Thus $J=G\times_{\G_m}\M_1$, of dimension $h+1$.
The Hodge actions share the Tate line. No minimization or absolute
differential independence is used. Keep the auxiliary copies of Section~\ref{sec:jets} to guarantee
constant ranks of the ambient jet maps. The
proof of Lemma~\ref{lem:jets} has $c=0$, requiring only the smooth
image germ. The mean order argument gives $\rho=h+1$. Apply this
with $z=1$ and use $\om_k(1)=-de/e$. The Fermat example uses only
the classical CM case for the constant group, with no multiple zeta
system.
\end{proof}

\subsection{Arbitrary intermediate coefficient fields}\label{sec:intermediate}
The larger-field case gives an exact answer even when the base does
not have a simple description by generators. For a tuple $z$ let
$U_z=\langle z_1,\ldots,z_s\rangle_\Q$.

\begin{cor}\label{cor:intermediate}
Assume the $\Fo$ case of Theorem~\ref{thm:rank}. For every subfield
$k\subseteq B\subseteq\Fo$ one has
\begin{equation}\label{eq:intermediate}
 \boxed{\quad
 \dim_\C\langle\om_B(z_i)\rangle
   = r_{\calL}(z) + \trdeg_B B(U_z\cap\calL) .\quad}
\end{equation}
In particular, for $\Q\tau\subset D\subset\calL$ a rational subspace
and $B=\acl\,\Fa(D)$, the answer is $r_D(z)$ under the fixed-system
inputs of Section~\ref{sec:constant} and the period orbit bound.
\end{cor}
\begin{proof}
Take a rational basis of $U_z\cap\calL$ and complete it to one of $U_z$.
The additional vectors give independent discrepancies over $\Fo$, hence
also after quotienting the space over $B$ by the span of the first
discrepancies. The first discrepancies are the ordinary differentials of
those logarithms, of rank $\trdeg_B B(U_z\cap\calL)$. This proves
\eqref{eq:intermediate}.

For the special base, finite lists of logarithms independent modulo
$\Q\tau$ are algebraically independent over $\Fa$. This follows either
from the $\Fa$ case of the theorem or directly by
Lemma~\ref{lem:fiber}, the torsor upper bounds and
\cite[Theorem 7.3]{M} on finite sums. Extend a basis of $D$ modulo
$\Q\tau$ and use finite support. The last term in
\eqref{eq:intermediate} then counts the dimension of
$(U_z\cap\calL)/(U_z\cap D)$.
\end{proof}

\paragraph{Descent criterion.}
More generally, under the $\Fo$ rank hypothesis put $H=B\cap\calL$.
The rank over $B$ equals $r_H$ on every tuple if and only if every
finite list in $\calL$ independent modulo $H$ is algebraically
independent over $B$. This follows immediately from
\eqref{eq:intermediate} by choosing a basis in $U_z\cap\calL$ modulo
$H$. Thus the rank descends to the algebraic closure of any directed
union of the fields $K_*\subset\Fo$ satisfying the hypotheses of
\eqref{eq:minidentity}. Indeed $H$ contains all the logarithms forced
by each $K_*$. The formula shows that the list is independent over
each of those fields, hence over their union and its algebraic closure.

One cannot always replace the second term by counting which
logarithms lie in the base. For $a=\log 2$, $b=\log 3$ and
$B=\acl\,\Fa(ab)$, the forms $da,db$ have rank one over $B$,
although no nonzero rational combination of $a,b$ lies in $B$.
Indeed $a,b$ are algebraically independent over $\Fa$ and the
Jacobian of $ab,ra+sb$ has determinant $sb-ra$, nonzero for
$(r,s)\in\Q^2\setminus\{0\}$. The lost direction in the differential
space is given by $b\,da+a\,db=0$.

\subsection{Exponential algebraic closure}\label{sec:ecl}
For $S\subset\C$ let $\operatorname{ecl}(S)$ denote exponential algebraic
closure in the usual complex exponential field. It consists of the
coordinates of nonsingular solutions of finite square systems of exponential
polynomial equations over $S$, allowing auxiliary variables. In particular
$E=\operatorname{ecl}(\varnothing)$ contains the algebraic numbers, $e$,
$\pi$, every logarithm of an algebraic number, and all further finite
iterations of field operations, algebraic solutions, exponentials and
logarithms. This closure also includes implicit solutions, for example
every solution of $w e^w=1$.

For the definition and field properties see
\cite[Definitions~3.1--3.2 and Lemma~3.3]{Ki}. For a subset $B$ write $d[B]$ for the complex span of its absolute
differentials and put $W_{\exp}=\langle\om_k(z):z\in\C\rangle_\C$ in
$\Omega^1_{\C/k}$. Kirby's theorem \cite[Theorem 1.1]{Ki} identifies
exponential algebraic closure with the common kernel of exponential
derivations vanishing on the parameters. Equivalently,
\begin{equation}\label{eq:kir}
        x\in\operatorname{ecl}(S)
         \ \Longleftrightarrow\ dx\in d[S]+W_{\exp}.
\end{equation}
Indeed linear functionals on the quotient are precisely the derivations
satisfying the exponential chain rule and killing $S$.

\begin{thm}[Restriction of exponential algebraicity]\label{thm:ecl}
Assume Theorem~\ref{thm:rank}. For either $(F,D)$ in that theorem,
$S\subset F$ and $B_S=\acl\,k(D,S)$,
\begin{equation}\label{eq:ecl}
    F\cap\operatorname{ecl}(S)=B_S,\qquad
    F\ \text{and}\ \operatorname{ecl}(S)
       \ \text{are linearly disjoint over }B_S .
\end{equation}
Thus on tuples from $F$, exponential algebraic dimension over $S$
equals transcendence degree over $B_S$. For $F=\Fa$ this gives the
base $\acl\,k(\pi)$ at $S=\varnothing$. For $F=\Fo$ the base is
$\acl\,k(\calL)$.
\end{thm}
\begin{proof}
The relative rank identity implies
\begin{equation}\label{eq:intersection}
                         d[F]\cap W_{\exp}=d[D].
\end{equation}
In fact any element of the intersection is a finite linear combination
of discrepancies. Choose a rational basis of their arguments modulo
$D$. Its discrepancies are independent modulo $d[F]$, so only discrepancies
of elements of $D$ remain. These are ordinary differentials since
$\exp D\subset k^\times$. Conversely those forms belong to both spaces.
Intersecting $d[S]+W_{\exp}$ with $d[F]$ now gives $d[B_S]$.
In characteristic zero, $dx\in d[B_S]$ is equivalent to $x$ being
algebraic over $B_S$. This proves the intersection statement by
\eqref{eq:kir} and gives the closure on every subset of $F$.

For linear disjointness observe that
$d[\operatorname{ecl}(S)]\subset d[S]+W_{\exp}$, so any differentials
of a transcendence basis in $F$ over $B_S$ stay independent modulo
$d[\operatorname{ecl}(S)]$. Thus every finitely generated subfield of
$F/B_S$ retains its transcendence degree after adjoining
$\operatorname{ecl}(S)$. Since $B_S$ is algebraically closed, the locus
of a finite tuple over $B_S$ is geometrically integral. Its base change
is irreducible of the same dimension, so the tuple has the same defining
ideal after extension of scalars. In particular every finite linearly
independent list stays linearly independent, proving \eqref{eq:ecl}.
\end{proof}

\begin{prop}[A converse using finite sets of parameters]\label{prop:converse}
Let $F\subset\C$ be algebraically closed and $D\subset F\cap\calL$
a rational subspace. Assume the absolute discrepancy theorem of
\cite{S}. The equality in \eqref{eq:rank} for $(F,D)$ is equivalent to
\[
   F\cap\operatorname{ecl}(S)\ \subseteq\ \acl\, k(D,S)
               \qquad\text{for every finite }S\subset F .
\]
\end{prop}
\begin{proof}
The forward implication was proved above. For the converse, suppose
$v\in W_{\exp}\cap d[F]$. Choose a finite set $S\subset F$ of least
cardinality with $v\in d[D]+d[S]$. If it contained $x$, the coefficient
of $dx$ would be nonzero by minimality. Since $d[D]\subset W_{\exp}$,
solving for $dx$ gives $dx\in W_{\exp}+d[S\setminus\{x\}]$.
By \eqref{eq:kir} and the assumed inclusion we have
$x\in\acl\, k(D,S\setminus\{x\})$. Thus $dx$ was redundant.
Consequently $S$ is empty and \eqref{eq:intersection} holds.

A tuple independent modulo $D$ remains independent over $\Q$ upon
adjoining any finite subset of a basis of $D$. The absolute theorem
gives independence of its discrepancies together with those ordinary
differentials. Since the latter span $d[D]$ as the finite subsets vary,
\eqref{eq:intersection} gives independence modulo $d[F]$.
\end{proof}

\begin{cor}\label{cor:tower}
Assume the rank identity \eqref{eq:rank} for an algebraically closed
subfield $F$ and a rational subspace $D\subseteq F\cap\calL$.
Let $S\subseteq F$, $T=\operatorname{ecl}(S)$ and $F'=\acl\, F(T)$.
Then for every finite tuple $z$ the rank of the discrepancies over $F'$
is $r_T(z)$.
\end{cor}
\begin{proof}
Modulo $d[F]$, the space $d[T]$ is spanned by $\om_k(t)$ for $t\in T$.
One inclusion holds since $T$ is closed under exponentiation.
Conversely, take a nonsingular system witnessing a point of $T$
as in \cite[Definitions 3.1--3.2]{Ki}. Write its coefficients in the
exponential ring generated by $S$ as expressions in $S$. Introduce a
variable for the argument of each exponential, including those occurring
in coefficients, with a defining equation in order of evaluation.
The new equations have a triangular Jacobian in the new variables
with diagonal entries one. Eliminating this block recovers the original
Jacobian by the chain rule, so nonsingularity is preserved.
All solution coordinates lie in $T$ by permutation of variables.
The resulting system has the form $P(u,\exp u)=0$ over $\Q(S)$.
Clearing nonzero coefficient denominators also converts any such
regular system into a witness over the ring generated by $S$.
If $A,B$ are its matrices of partial derivatives in the two slots,
then
\[
  A\,du+B\,d(\exp u)=0\pmod{d[F]},\qquad
  A+B\operatorname{diag}(\exp u)\ \text{is invertible}.
\]
Quotient further by the indicated discrepancies. The first identity
then gives
\[
                    (A+B\operatorname{diag}(\exp u))\,du=0 .
\]
It follows that $du=0$ in this quotient, proving the span assertion.
Since $D\subseteq T$, the rank identity for $F$ on each finite
tuple enlarged by elements of $T$ now gives the required rank after
quotienting by $d[F'] = d[F]+d[T]$. Any dependence uses only
finitely many of the added terms.
\end{proof}

Equivalently, every additive map $\C\to\C$ killing $D$ is realized
as $\delta z-\delta(e^z)/e^z$ for a derivation annihilating $F$.
Choose a rational basis modulo $D$, prescribe the linear functional
on its independent discrepancies and extend to the differential space.
The analogous statement for $F'$ uses $T$ in place of $D$.

\section{Exponentials over all ordinary periods}\label{sec:kz}

We now take $F=F_{\rm KZ}$ as defined in Section~\ref{sec:rank}.
Here we will use only the arithmetic group of the constant system.
Its dimension need not be assumed to equal the transcendence degree
of its matrix for either Proposition~\ref{prop:kzone} or
Theorem~\ref{thm:kzclosed}. We first give the geometric construction
and the modification to the arithmetic argument that make this possible.

\subsection{Presentations of ordinary periods}\label{sec:ordinary}
By \cite[Theorems 9.4.2, 11.2.1
and 11.2.4]{HMS}, it suffices for the period generators to include
Tate lines and cohomology of pairs $(X,D)$ with $X$ smooth
quasi-projective and $D$ a strict normal crossings divisor. Work over
$k$ with smooth components $D_i$. A proper modification which
is an isomorphism off $D$ and has strict normal crossings reduced
inverse image preserves relative cohomology by proper base change
for extension by zero \cite[Expos\'e XII, Theorem~5.1]{SGA}. All data may be
defined after a finite extension. We extend the suspension of \cite[\S3]{Z}
to divisors that need not be principal.

Write $b$ for the number of components and $\sigma_i$ for the
canonical section of $\mathcal O_X(D_i)$. Over $X$ take
$u_i\in\A^1$ and $v_i\in\mathcal O_X(D_i)$ with
$u_i v_i=\sigma_i$. The resulting variety $R$ is quasi-projective by construction
and smooth by the local normal crossings equations. The commuting algebraic retractions
$r_i$ setting $(u_i,v_i)=(1,\sigma_i)$ define the projector
$\epsilon=\prod_i(1-r_i^*)$. Put $R_D=R\times_X D$ and
$R^\circ=\{u_1\cdots u_b\ne0\}$. There are isomorphisms
\[
 \epsilon H^{a+b}(R)
  \ \longleftarrow\ \epsilon H^{a+b}(R,R_D)
  \ \longrightarrow\ \epsilon H^{a+b}(R^\circ,R_D\cap R^\circ)
  \ \simeq\ H^a(X,D)(-b).
\]
Indeed over an intersection of components the factor with
$\sigma_i=0$ contracts to its zero section and then to $(1,0)$.
Thus $r_i$ there is homotopic to the identity. Thus $\epsilon$ kills
the first page for the finite closed cover by the inverse images of
the $D_i$ and, by idempotence, kills $H^*(R_D)$.
For the middle arrow compare the relative direct images on $X$.
Away from $D$ they agree. Near $D$ trivialize the line bundles and
use the vanishing sections as part of a coordinate system on a
small polydisk. In these coordinates scaling $(u_i,v_i)$ by a real
factor $t$ scales the corresponding base coordinate by $t^2$.
In every remaining factor keep $u_i$ and solve for $v_i$.
This contracts the pair into its boundary as $t$ goes to zero.
On $R^\circ$ do the same on the base keeping \emph{all} $u_i$ fixed.
Thus both relative direct images have zero stalk cohomology on
$D$. Finally $R^\circ=X\times\G_m^b$ and the projector selects
the degree-one class on each torus. These algebraic maps and external
products respect all three realizations by functoriality.

Only the smooth $R$ and the algebraic projector are needed in
\cite[\S8.1]{M}. For a smooth variety of pure dimension $a$, the dual of $H^i$ is
$H_c^{2a-i}(a)$ by Poincar\'e duality. A smooth compactification
with strict normal crossings boundary expresses this compactly
supported group by the same construction. Thus the required duals
have compatible presentations. Kummer paths and their duals are
covered by \eqref{eq:kum} and their Tate determinants.

These systems suffice for any finite set of coefficients from the
period fraction field, and up to algebraic extension for elements of
$F$. Conversely their entries are in $F$. This includes the curve
pairs of Section~\ref{sec:constant} and the multiple zeta values
by the presentation in \cite[\S3]{Z}. Also $\calL\subset F$ by
integration of $dt/t$ between algebraic points. Include the Tate line
explicitly. After a finite extension, \cite[Theorem 7.3]{M} supplies
the connected rational arithmetic group $G$ of a finite fixed system
and gives
\begin{equation}\label{eq:lower}
                 d_0=\trdeg_k k(P)\ \ge\ h=\dim G .
\end{equation}

\subsection{Mean order for an arithmetic chain}\label{sec:nonhodge}
Use the construction in Sections~\ref{sec:common}--\ref{sec:mean}
with this $P$. When adding constant paths we may still use
Lemma~\ref{lem:min} and the arithmetic part of
Proposition~\ref{prop:joint}. For the next two results we use the
rank $\rho$ in Section~\ref{sec:test} without imposing
\eqref{eq:rankbounds}. One may distinguish a nonconstant monomial
in $Y$ of transcendental value instead of $t$.
The actual orbit estimate, small rational bases, simultaneous
active frames and returns use the ambient presentations and the
arithmetic group. All remain available. What needs a replacement
is the use of the Hodge structure on the chain in \eqref{eq:mean}.

We use the vocabulary of \cite[\S\S5.1--5.2]{M}. Each lattice coordinate gives two real copies of the group of
binary digits on a band. The resulting finite group is called a
complex wire. On its character group the comparison assigns states
with an order and an additive size. For a state recording a subgroup,
the size is the limiting logarithm of the subgroup order divided by
$\log K$. We use residues, the states induced on a subgroup and
a quotient \cite[Theorem~D.9]{Ad}.
For a flag state the active filtration here is the transverse
filtration of Section~\ref{sec:jets} and the dormant filtration is
the Hodge filtration. We will compute sizes only for two auxiliary
flag states, using the order comparison as in
\cite[proof of Theorem 7.3]{M}.

Let $a_*=C_Vd$ bound
the absolute weights and Hodge indices of the \emph{ambient} system
$\U$, including all auxiliary copies. Fix $d,n$ throughout the limit.

For fixed $d,n$ the dimensions of the corrected steps are constant
on each connected sheet by the minors and the gap. To bound their
limit superior, take a subsequence realizing it with $q$ and all step
dimensions fixed, and a nonprincipal ultrafilter on this subsequence.
All state sizes below are limits along it.

Choose the ranges for the actual and both auxiliary states, including
the row targets below, before taking the grids. On a sufficiently
wide full band $[-R,R]$ take the subgroup residue
at $B_1$ and then the quotient by $B_0$ of the ambient state in each
packet. Denote the resulting state by $X_i$ for packet $i$. We use
the lattice of $Q_d$ but make no identification of $X_i$ with a flag
state on $Q_d$. As in \cite[proof of Proposition 7.1]{M}, subdivide
into a fixed number greater than $2R/\epsilon$ of nearly equal
subbands. In the macroscopic limit,
\[
                   \operatorname{size}X_0
      \le \sum_{i=1}^q \operatorname{size}((e_0)_!X_i).
\]
Indeed, on a grade of at most $m$ digits, the joint kernel of the
chosen translated rows has order at most the square of the orbit
index, by elementary divisors on the two copies. Its logarithm is
$o(\log K)$. Apply the row bound \cite[(5.1)]{M} on each grade,
then Theorem~5.5 of that paper once to all the row images on these
grades. The saturated chain is preserved at full depth, and each
translated row becomes $e_0$ in its packet on the grade in question.
Sum over the grades using \cite[(5.2)]{M}. All measurements here
are on the actual ambient states. No auxiliary state is transported.

For the bounds within each packet use the grid just obtained.
Replace the active filtration on the ambient space before taking
any residues, as allowed by \cite[Theorem 5.2(2)]{M}. Keep that
replacement and introduce two auxiliary flag states on the same
lattice. The lower one has a single weight $a_*$ and a single dormant
index $-a_*$. The upper one has weight $-a_*$ and dormant index $a_*$.
The two identity maps from the lower to the actual state and from
there to the upper preserve weights and both flags, so they are arrows
by \cite[Theorem 5.2(3)]{M}. The residues along our chain preserve
this order by \cite[\S5.1]{M}.

Both auxiliary residues are the states of the induced flags by
\cite[Theorem 5.2(4)]{M}, applied twice. For the active flag the
simultaneous frame constructed by minors remains $t$-tempered on
restriction to $B_1$ in its saturated basis, since the basis and
its integral completion have subpower entries and the adapted
subframe is invertible on its span. For the dormant flags take
subpower lattice frames adapted to the chain. Moving coordinates
rescale all columns by the same factor, so a common scalar
renormalization gives tempered frames, also on $B_1$.
There is no arithmetic comparison of these auxiliary states.

The lower residue in packet zero has size
\[
  2Rq-a_*q+2\eta_{(0)}\sum_{j=1}^n\dim(\filt'_p)^j
          -2(1-\eta_{(0)})a_*q
  \ \ge\ 2Rq-3a_*q+2\eta_0\sum_{j=1}^n\dim(\filt'_p)^j .
\]
In each destination packet $e_0$ maps the upper residue to a single
complex wire of weight $-a_*$, dormant index $a_*$ and active index
zero, since it kills the first positive step. It is a subpower
integral row. The row pushforward preserves order, so its size on
the actual residue is at most the wire's size
$2R+a_*+2(1-\eta_{(i)})a_*\le 2R+3a_*$. Here we have used the size
formula of \cite[Theorem 5.2(1), (5.3)]{M} on a band large enough for
all these fixed ranges. Subtracting $2Rq$ proves
\[
 \limsup_{K\to\infty}\frac1q\sum_{j=1}^n\dim(\filt'_p)^j
       \le \frac{3C_V}{\eta_0}d .
\]
Only the constant changes. The uniformity in $d,n$ is the uniform
lower bound for the active length in \cite[Theorem 5.2]{M}.

\subsection{One endpoint and several endpoints}

\begin{prop}[One moving exponential over ordinary periods]\label{prop:kzone}
Assume Section~\ref{sec:inputs}\textup{(i)--(ii)} and
\cite[Theorem~7.3]{M}. For any $z\in\C$ with $e^z$ transcendental
over $k$ one has $\om_{F_{\rm KZ}}(z)\ne0$. In particular
$e$ is transcendental over $F_{\rm KZ}$. Thus
$\ker\om_{F_{\rm KZ}}=\calL$.
\end{prop}
\begin{proof}
By finite support it suffices to work over $k(P)$ for any finite
ordinary system as above, including the Tate entry. After a finite
extension its arithmetic group $G$ is connected and rational by
\cite[Theorem~7.3]{M}. Write $d_0=\trdeg_k k(P)$ and $h=\dim G$.
We use no upper bound on $d_0$.

Suppose $\om_{k(P)}(z)=0$. Take $s=1$, $r=0$ and distinguish $Y$
in the construction of Section~\ref{sec:test}. The rank $\rho$ of
the discrepancy image is $d_0$, since $dZ'-dY/Y$ lies in the span
of $dX$ at the generic point. Shrink the base so both ranks are
constant. On every lifted component $Y$ is nonconstant. A divisor
with nonzero order of $Y$ supplies a nonzero geometric translation
by the winding argument of Proposition~\ref{prop:joint}. Thus
$J=G\times_{\G_m}\M_1$ has dimension $h+1$. This uses only the
surjection to $G$, the common Tate action and the winding.

Choose generators of the defining ideal of $G$ in $\GL(V)$ and
clear determinant denominators. Their degrees have a fixed bound
$D$ and their common tangent kernel at $1$ is $\Lie G_\C$.
For $d\ge D$ they belong to $I_{d,\C}$ as polynomials on the
matrix factor. On the smooth discrepancy image germ at $1$,
projection to the matrix factor has rank $d_0$ by
\eqref{eq:phi}. Therefore at least $d_0-h$ of the generator
differentials are independent there. Choose that many
($d_0\ge h$ by \cite[Theorem~7.3]{M}). Their common zero germ
on the image is smooth of dimension $h$. Use the correction
in Lemma~\ref{lem:jets} with these equations. It requires only
that the chosen polynomials lie in $I_{d,\C}$, so
\[
 \codim(\filt'_p)^j\le\binom{h+j-1}{h},
 \qquad q\ge\binom{d+h+1}{h+1}.
\]
The first bound gives $O_L(d^h)$ for $j\le n=Ld$. The two
auxiliary flag states give a mean upper bound of $3C_Vd/\eta_0$.
Taking an integer $L>3C_V/\eta_0$ and then $d$ sufficiently large,
the mean is at least $Ld-O_L(1)$ at every point, a contradiction
as the scales tend to infinity. Finally $e$ is transcendental over
$k$ by Hermite--Lindemann and $\om_{F_{\rm KZ}}(1)=-de/e$.
The reverse kernel inclusion uses $\calL\subset F_{\rm KZ}$.
\end{proof}

\begin{thm}[Arguments algebraic over the endpoints]
\label{thm:kzclosed}
Assume Section~\ref{sec:inputs}\textup{(i)--(ii)},
\cite[Theorem~7.3]{M} and \cite[Lemma~3.1]{S}.
Write $F=F_{\rm KZ}$ and $y_i=\exp z_i$. If each $z_i$ is algebraic
over $F(y_1,\ldots,y_s)$, then
\[
 \trdeg_F F(z,y)=\trdeg_F F(y)
 =\dim_\C\langle\om_F(z_i)\rangle=r_{\calL}(z).
\]
\end{thm}

\begin{proof}
Choose a sublist of the endpoints giving a multiplicative basis
modulo $k^\times$ after tensoring with $\Q$. The omitted endpoints
are algebraic over the chosen ones. Their arguments are rational
linear combinations of the retained arguments modulo $\calL$,
which is contained in $F$ and killed by $\om_F$. Thus the hypothesis
survives, and it suffices to treat a multiplicatively independent
list modulo $k^\times$, renumbered $1,\ldots,s$.

\smallskip\noindent
\textit{A shortest relation.}
Suppose the endpoints are algebraically dependent over $F$.
They are then dependent over the fraction field of the period ring.
Over this last field choose a polynomial relation with the fewest
nonzero monomials. Include its coefficients in a finite ordinary
matrix field $k(P)$, enlarging $P$ so each $z_i$ is algebraic over
$k(P,y)$. This is possible by transitivity of algebraicity and
finite support. Include Tate and make the finite choice of constant
Kummer paths in Lemma~\ref{lem:min} among enlargements of this system.
This uses \cite[Theorem~7.3]{M} for rationality after finite extension
and \cite[Lemma~3.1]{S}, with no upper bound on $\trdeg_k k(P)$.

On the algebraic locus $W$ of Section~\ref{sec:test}, after clearing
denominators, we have
\[
               \sum_{\mu\in B} f_\mu(X)Y^\mu=0 .
\]
Every proper nonempty subsum is nonzero at $x$. Shrink over $k$ to
keep them nonzero and to keep nonzero a leading coefficient in an
algebraic equation for each $Z'_i$ over $k[X,Y]$. Distinguish $Y^\lambda$, where $\lambda$ is the difference of
two distinct exponents in $B$. Include it as an affine coordinate,
using that the $Y_i$ are units. Its value at $x$ is transcendental
over $k$.

\smallskip\noindent
\textit{The winding line.}
At $p$ let $B_p$ be the smooth analytic image germ of
$\Phi_p$ from \eqref{eq:phi}, shrinking $W$ so its rank is constant.
Consider any $v\in\C^s$ with $\lambda v\ne0$.
We claim that the germ of the line
\[
            (1,1,0,\xi v),\qquad \xi\in(\C,0),
\]
with zero translation on the constant paths, cannot be contained
in $B_p$. Otherwise lift it to a holomorphic arc through $p$ by
the constant rank theorem. Along that arc $X=X(p)$, and writing
$V_i$ for the restrictions of $Y_i$ we have
\[
 E_i=\log(V_i/Y_i(p))=Z'_i-Z'_i(p)-t(p)v_i\xi ,
 \qquad E_i(0)=0.
\]
Each $Z'_i$ on the arc is algebraic over $\C(V)$ by the leading
coefficient condition. If every $V_i$ were constant then all $Z'_i$
would be constant, contrary to $v\ne0$.

Use the field of meromorphic germs at zero with derivation
$d/d\xi$, whose constants are $\C$. Let $b$ be the multiplicative
rank of $V$ modulo $\C^\times$. It is the rational linear rank of
$E$ modulo $\C$ since $dE_i=dV_i/V_i$. The derivative matrix has
rank one. Ax's differential theorem \cite[Theorem~3]{Ax}, in the rank form
of \cite[Theorem~5.1]{Ki}, gives
\[
 b+1\le\trdeg_\C\C(E,V)\le\trdeg_\C\C(\xi,V)\le b+1 ,
\]
where the middle inequality uses algebraicity of $E$ over $\C(\xi,V)$.
Hence $\xi$ is transcendental over $\C(V)$ and $\trdeg_\C\C(V)=b$.
In particular $V^\lambda$ is nonconstant. Otherwise $\lambda E=0$
would make $t(p)(\lambda v)\xi$ algebraic over $\C(V)$.

The lattice of rows $\nu$ with $V^\nu$ constant is saturated.
Complete a basis to a unimodular matrix. The remaining $b$ monomials
generate $\C(V)$ over $\C$ and are algebraically independent.
Consequently distinct characters modulo the constant rows are
linearly independent over $\C$. On the arc, group the terms of the relation by
these characters. There are at least two classes since $V^\lambda$
is nonconstant. Each class must vanish separately, giving a
vanishing proper subsum at $p$, a contradiction.

\smallskip\noindent
\textit{Uniform contact.}
As in \cite[Lemma~5.1]{S}, shrink the affine open over $k$ and
invert one fixed full-rank minor of the differential of $\Phi_p$.
By \eqref{eq:phi} its Taylor coefficients in local \'etale coordinates
are regular in $p$ since normalized logarithms expand by $\log(1+u)$
at $u=0$. Vary only the source coordinates of the minor. Recursive
inversion on this slice divides only by units, and its image is
the whole germ by constant rank. The resulting graph equations of
$B_p$ have Taylor coefficients over $k[W]$. On substituting the line,
the coefficients belong to $k[W][v_1,\ldots,v_s]$. The ideals
generated by these coefficients through order $N$ stabilize by
Noetherianity. There is therefore a fixed $C$ such that for each $p$ and each
such line, at least one graph equation has order between $1$ and
$C$ on that line.

\smallskip\noindent
\textit{The corrected jets.}
On each component the arithmetic part of
Proposition~\ref{prop:joint} gives $J=G\times_{\M_r}H$.
Since $Y^\lambda$ is nonconstant on the component, winding gives a
line of $J$ as above with $\lambda v\ne0$. Thus some graph equation
$\Psi_p$ of $B_p$ has order $1\le u\le C$ on $J$.
The local analytic ideal of $J$ at $1$ has generators of bounded
degree independent of the component. Use fixed generators for $G$
after clearing determinants, the equations identifying repeated
Tate and constant Kummer entries, and a basis of the linear
equations \eqref{eq:Kumimage}. The last equations have independent
linear parts in the new translations, so they cut out a smooth
affine bundle after imposing the first two sets. The degree bound depends only on $G$, since the remaining
generators are linear. Take $d$ at least this large before the
common spreading and the choice of component. These generators
then belong to $I_{d,\C}$.

Put $m=\dim J\ge1$. Restrict to the local analytic ring of $J$ at
the identity modulo $(\Psi_p,\mf_1^j)$. The kernel on $Q_{d,\C}$ is
contained in $(\filt'_p)^j$. Indeed lift its defining identity to
the ambient germ. The $\Psi_p$ term vanishes under $\Phi_p$, terms
of order at least $j$ retain that order, and the multiples of the
ideal generators admit the corrections in Lemma~\ref{lem:jets}.
Orders add under multiplication in regular parameters on $J$.
Thus multiplication by $\Psi_p$ modulo order $j$ is injective
on polynomials in those parameters of degree $<j-u$. It follows that
\[
 \codim(\filt'_p)^j\le
 \binom{j+m-1}m-\binom{\max(j-u,0)+m-1}m
 =O(j^{m-1}).
\]
The implicit constant is uniform since $m$ is bounded.
With $q\ge\binom{d+m}{m}$ and $n=Ld$, the mean is at least
$Ld-O_L(1)$. Choose an integer $L>3C_V/\eta_0$, then a sufficiently
large fixed $d$, then let the arithmetic scales tend to infinity.
This contradicts the two-flag estimate and proves independence of $y$.

\smallskip\noindent
\textit{The differential conclusion.}
If the $\om_F(z_i)$ did not span the differentials of $y$, some
$F$-derivation $\delta$ of $\C$ would satisfy
$\delta y_i=y_i\delta z_i$ for all $i$ and $\delta y_j\ne0$ for
some $j$. Put $K=\ker\delta$ and let $a$ be the multiplicative
rank of $y$ modulo $K^\times$, equivalently the rational linear
rank of $z$ modulo $K$. Ax's theorem again gives
\[
  a+1\le\trdeg_K K(z,y)=\trdeg_K K(y)\le a,
\]
impossible since $F\subset K$. Conversely $dz_i$ lies in the span
of the $dy_j$ by separability. This proves the claimed equality.
\end{proof}

This proves assertion (b) in Section~\ref{sec:rank}. In addition to
$z\in F^s$, it allows implicit equations. For example,
if $w\exp w=a\in F^\times$, then $w=a/\exp w$. Thus whenever
$\exp w\notin k^\times$, both $w$ and $\exp w$ are transcendental
over $F$. For $a\in k^\times$ this proviso follows automatically
from Hermite--Lindemann.

\subsection{An additional hypothesis for arbitrary tuples}
The preceding argument uses the algebraicity of the $Z'_i$ over
the matrix and endpoint coordinates. Without this, a line in the
image germ can in principle lift with all $Y_i$ constant and some
$Z'_i$ varying. The next assertion uses a different input.

\paragraph{Hypothesis G.}
For every finite sum of cohomologies of smooth quasi-projective
varieties over $k$, let $P$ be its Betti-to-de Rham matrix and $G$
the connected dyadic group over a field of definition. Assume
\[
                      \trdeg_k k(P)\ \le\ \dim G .
\]
The rationality of $G$ in Betti coordinates and the reverse
inequality follow from \cite[Theorem 7.3]{M}.

\begin{cor}\label{cor:kz}
Under Hypothesis G and the inputs of Section~\ref{sec:inputs}\textup{(i)--(iii)}
and \cite[Theorem~7.3]{M}, the full formula \eqref{eq:rank} holds
for $(F,D)=(F_{\rm KZ},\calL)$. In particular
\[
 F_{\rm KZ}\cap\operatorname{ecl}(\varnothing)=\acl\,k(\calL).
\]
\end{cor}
\begin{proof}
The hypothesis passes from a finite sum $T$ to every compatibly
presented system $V$ obtained from $T$ by sums, tensors, duals
and subquotients. Indeed the locus of $P_T$ in the invertible
matrices equals $P_TG_{T,\C}$ by \cite[Theorem 7.3]{M},
irreducibility and equality of dimensions. The comparison of $V$
is obtained on this orbit by the indicated operations in fixed
bases. The orbit maps into $P_VG_{V,\C}$, since the arithmetic
action on $V$ is the image of $G_T$. The map is rational over $k$
near $P_T$, as is seen in bases adapted to the defining
subquotients. Its image closure is therefore the locus of $P_V$,
giving the upper bound. This argument concerns the fields and
arithmetic images. For the compatible presentations of duals we
use the preceding compactification and suspension.
In particular $\Q(-1)=H^1(\G_m)$ supplies the Tate twists by
duality, and the suspension realizes the relative cohomology
of the Kummer pairs. Thus the weakened hypothesis applies to
the systems enlarged in Lemma~\ref{lem:min}.

We have now recovered both rank estimates in \eqref{eq:rankbounds}.
Use Lemma~\ref{lem:jets} and the contradiction of
Section~\ref{sec:mean} with $C_*=3C_V/\eta_0$ from
Section~\ref{sec:nonhodge}. Finite support and the inclusion
$\calL\subset F_{\rm KZ}$ give the asserted relative rank. The
proof of Theorem~\ref{thm:ecl} gives the intersection.
\end{proof}

\subsection{Reading the fixed comparison in the public release}\label{sec:bridge}
Here we explain how to deduce Hypothesis G from public Lean
results of OpenAI, taking their concrete cochain constructions in
classical terminology. This translation is a mathematical argument.
The only identifications we need are an inclusion of comparison
fields and equality of the dimensions of the dyadic groups. In
particular no identification of Hodge filtrations is required.

Work over a common number field $E\subset k$ and take arbitrary
finite sums of $H^i(X)$, allowing different $X$ and $i$.
We may suppose $X$ smooth affine. Indeed an affine space bundle
with affine total space as in \cite[Lemme~1.5]{Jou} and
\cite[\S8.1]{M} induces isomorphisms
in all three realizations by pullback. This reduction allows
nonproper varieties.

Use the
\href{\lean/Proofs/PeriodComparison.lean\#L558-L561}{assembled
fixed comparison} with its
\href{\lean/MumfordTate/G/ComparisonTheorem.lean\#L20-L40}{applicability,
closure and conclusions}. For each summand take the singleton
cell of $X$ over $E$ at the given complex embedding. The
\href{\lean/MumfordTate/Realization/Actual.lean\#L92-L108}{frame
and cell assertions} give a geometric system in a rational
Betti and an $E$-de Rham basis. Take their direct sum using
\href{\lean/MumfordTate/G/BaseDefs.lean\#L18-L21}{closure} and
\href{\lean/Groups/RSys/Defs.lean\#L163-L169}{the sum clause}.
By the
\href{\lean/MumfordTate/Realization/Sys.lean\#L77-L94}{frame identities}
and the sum construction, both the \href{\lean/Groups/RSys/Defs.lean\#L93-L98}{complex matrix}
$P_*$ and the
\href{\lean/MumfordTate/Realization/Etale.lean\#L96-L105}{dyadic
action} $\rho_*$ are block sums for the same Galois group.

For the translation, the
\href{\lean/Geo/Topos/Defs.lean\#L5-L19}{sheaf model} records
sections as families of germs at a conservative family of points.
The \href{\lean/Geo/Topos/Godement.lean\#L6-L25}{Godement
resolution} computes ordinary hypercohomology for the bounded
below complexes of forms, constants and singular cochains used below.
By the \href{\lean/MumfordTate/Realization/Actual.lean\#L25-L34}{cell
comparison}, $P_*^{-1}$ records the complex images of de Rham
basis elements in Betti coordinates. On smooth singleton cells the
\href{\lean/Proofs/GeometricPeriodFields.lean\#L490-L511}{assembled
geometric comparison} gives the
\href{\lean/Geo/Deligne/PeriodOps.lean\#L245-L254}{formula on
ordinary de Rham classes}. A closed algebraic form on the affine
$X$ defines a class in the
\href{\lean/Geo/Log/Naive.lean\#L164-L176}{naive complex}
by the map from global sections, then in the comparison complex
by \href{\lean/Geo/Deligne/Comparison.lean\#L133-L135}{\texttt{fromN}},
which is bijective here. The log structures here consist of units, so
$d\log f=f^{-1}df$ and the
\href{\lean/Geo/Log/Kaehler.lean\#L104-L113}{relative differentials}
are K\"ahler differentials. The formula identifies its image with
the singular class having the same holomorphic de Rham class.
Indeed the analytic map is
\href{\lean/Geo/An/Sheaf.lean\#L184-L202}{evaluation on complex points}
on functions and
\href{\lean/Geo/Log/Comparison.lean\#L138-L146}{pullback}
on forms. On a smooth chart,
\href{\lean/Geo/An/Plots.lean\#L6-L36}{holomorphic plots} include the chart
parametrization, and coordinate functions of every such plot are
holomorphic. Thus testing germs on plots gives the usual holomorphic
germs. The \href{\lean/Geo/Log/Hol.lean\#L112-L135}{analytic chain rule}
identifies their differentials with the free module on the
coordinate differentials, with the partial derivatives giving
the inverse. The
\href{\lean/Geo/Betti/Wrapper.lean\#L27-L32}{singleton Betti group}
is ordinary singular cohomology, and its
\href{\lean/Geo/Betti/Zigzag.lean\#L7-L18}{comparison}
is via the constant sheaf and sheafified singular cochains.
This is the classical comparison \cite[Theorem~1]{Gr}. Global forms compute the
algebraic de Rham cohomology on a smooth affine. Expressing their
classes in the chosen $E$-basis and using the rational Betti basis
therefore gives $k(P)\subseteq k(P_*)$ for the classical matrix $P$.

The \href{\lean/MumfordTate/Realization/Actual.lean\#L44-L52}{action
clause} computes $\rho_*$ by pullback along the
\href{\lean/MumfordTate/H/AJGeomEtale.lean\#L27-L45}{Galois automorphisms}
of the geometric fibers. The complexes use the
\href{\lean/Deep/Et/Site.lean\#L9-L37}{small \'etale site} and
\href{\lean/Deep/Et/Cohom.lean\#L51-L74}{constant coefficients}.
The \href{\lean/Deep/Et/Adic.lean\#L353-L385}{adic groups} for a
\href{\lean/Deep/Et/AdicOps.lean\#L242-L278}{singleton} are
$\big(\varprojlim_n H^i_{\mathrm{et}}(X_k,\Z/2^n)\big)
 \otimes_{\Z_2}\Q_2$ with the usual pullbacks. Consequently the
dyadic image has classical Zariski closure dimension $h$, independently
of the chosen dyadic bases.

Finally let $H$ denote the full group in the fixed comparison.
The \href{\lean/MumfordTate/G/ConclusionDefs.lean\#L44-L68}{component
and torsor assertions} say that $H$ is cut out by its rational
relations and that the complex zero set of the $E$-relations of
$P_*$ is $P_*H$. The
\href{\lean/MumfordTate/G/NativeDefs.lean\#L59-L64}{native monodromy
assertion} at $2$ identifies the ideal of $\rho_*$ with the
extension to $\Q_2$ of the ideal of rational relations of $H$.
These are ordinary polynomial ideals in
\href{\lean/Groups/Group/Relations.lean\#L25-L60}{matrix and inverse
matrix entries}. Invariance of dimension under field extension
therefore gives
\[
       \trdeg_k k(P)\le \trdeg_E E(P_*)=\dim H=h.
\]
The full algebraic group and its identity component have the same
dimension. No assertion about arbitrary moving systems is used here.

Thus the full ordinary-period conclusion uses the fixed comparison
through exactly Hypothesis G, in addition to the written inputs
in Corollary~\ref{cor:kz}. The release also gives a
\href{\lean/MumfordTate/KZ/FieldsDefs.lean\#L27-L36}{period field
identification} and its
\href{\lean/Proofs/ComparisonAndExponentials.lean\#L942-L948}{assembly}.
Our reduction of the period generators to smooth systems in
Section~\ref{sec:ordinary} does not require that identification.
The arguments for Proposition~\ref{prop:kzone} and
Theorem~\ref{thm:kzclosed} do not require any of the Lean results in
this subsection.

\section{Gamma packets and odd zeta values}\label{sec:gamma}
We give details of the arithmetic specialization because the choice of
coefficient field changes the answer.

\subsection{The constant-period calculation}
The equality $\trdeg_k k(P)=h$ proved in Section~\ref{sec:mean} also
follows, without moving paths, from \cite[Theorem 7.3]{M} and
\eqref{eq:upper}. In cohomology the orbit acts on the \emph{inverse}
of Betti-to-de Rham comparison, so the matrix of integrals is acted on
by left multiplication. In homology the same integrals occur in the
transpose of that matrix. Inversion and transposition preserve the
generated field. When using characters below we use cohomology.

Write $K_0$ for the geometric matrix field and $K_N'$ for the $V_N$
matrix field, both with $\tau$ included. Lemma~\ref{lem:fiber} and
the upper bounds force
\[
 \trdeg_{K_0}K_0 K_N'=\trdeg_{k(\tau)}K_N'=\dim H_N-1 .
\]
Indeed equality for the total field forces equality in each upper
bound and in the subtraction for the shared Tate line. A transcendence
basis over $k(\tau)$ therefore stays independent over $K_0$. By
\cite[Theorem 1.1]{Z} the distinct odd single zeta values of weights
at least three are independent over $k(\tau)$. By extending any
finite sublist to such a basis, they remain independent over the
algebraic closure of the field of all $1$-motive periods, using finite
support. This last assertion concerns the geometric field \emph{before}
adjoining $\mathcal Z$.

\subsection{Weights of Gamma values}
Fix $N\ge2$, $U_N=(\Z/N\Z)^\times$ and $\gamma_m=\Gamma(m/N)$
for $1\le m<N$. Write
\[
              w_\pi(u)=1,\qquad w_m(u)=\{um/N\}
                   \quad (u\in U_N).
\]
Braces mean fractional parts. For a list $b$ from $\pi,\gamma_1,\ldots,
\gamma_{N-1}$ let $W$ be the matrix of these columns. General rational
arguments away from poles reduce to a common denominator by recurrence,
allowing nonzero algebraic factors and positive integers.

\begin{prop}\label{prop:weights}
Assume \cite[Theorem 7.3]{M} for the indicated CM systems.
A Laurent monomial $b^a$ is algebraic if and only if $Wa=0$.
Monomials of distinct weights are linearly independent over $k$,
and the transcendence degree of the list is $\rk_\Q W$.
The full rank for $N>2$ is $1+\varphi(N)/2$. At $N=2$ it is one.
\end{prop}
\begin{proof}
For $N=2$ use $\Gamma(1/2)^2=\pi$ and the transcendence of $\pi$. For $N\ge3$ put
$B_j=B(1/N,j/N)$ for $1\le j\le N-2$. We recall the Fermat period calculation
of Rohrlich \cite[Appendix, pp.~208--210]{Gross}. On the smooth projective
Fermat curve $x^N+y^N=1$, integrate $y^{j-N}dx$ along the positive
arc from $(0,1)$ to $(1,0)$. Substituting $t=x^N$ gives $B_j/N$.
For $\xi$ a primitive $N$th root, let $\sigma_x,\sigma_y$ multiply
one coordinate by $\xi$. Applying $(1-\sigma_x)(1-\sigma_y)$ to
the arc kills its boundary and multiplies the integral by
$(1-\xi)(1-\xi^j)\ne0$.

The differentials $x^{a-1}y^{b-N}dx$ for $a,b\ge1$, $a+b<N$ are
regular. At $y=0$ use $x^{N-1}dx=-y^{N-1}dy$, and at infinity the
order is $N-a-b-1$. Their characters are distinct and their number
is the genus. Together with their conjugates they yield distinct
one-dimensional eigenspaces on $H^1$. The Mumford--Tate group
centralizes the two automorphisms, hence is a torus, and the Jacobian
has CM. Its connected dyadic group is this torus by \cite[\S4]{Yu}.
Include $\Q(-1)$, whose inverse comparison is $\tau$. The automorphisms
act compatibly on both sides, and their eigenspaces have bases over
$k$. Thus the nonzero cycle integrals just computed are algebraic
multiples of the corresponding diagonal comparison entries.

Use a Hodge cocharacter acting by $t^p$ on type $(p,q)$, so the Tate
entry has exponent one. Reversing the convention negates all pairings.
The conjugates of this cocharacter generate the Mumford--Tate torus.
The Galois action permutes the eigencharacters through $U_N$ because
the two Betti operators are rational and split over the cyclotomic
field. The exponent for $(1,j)$ at $u$ is the holomorphic indicator
\[
   1-w_1(u)-w_j(u)+w_{j+1}(u)
       =w_1(-u)+w_j(-u)-w_{j+1}(-u).
\]
The sum of the two fractions cannot equal one. Relabel $u$ by $-u$,
so $B_j$ has column $d_j=w_1+w_j-w_{j+1}$. This pairing detects
characters faithfully. It involves conjugation of the cocharacters,
without any supposition that a permutation of numerical periods is a
field automorphism.

Reflection and the beta identity \cite[(5.5.3), (5.12.1)]{DLMF} give
\begin{equation}\label{eq:gamma}
 \gamma_1^N=\frac{\pi}{\sin(\pi/N)}\prod_{j=1}^{N-2}B_j,\qquad
 \gamma_m=\frac{\gamma_1^m}{\prod_{j<m}B_j}.
\end{equation}
In particular all $\gamma_m$ are algebraic over abelian periods with
$\tau$. Since $\sum d_j=Nw_1-\mathbf1$, the $N$th powers of the
Gamma entries have character columns $Nw_m$. For any integral monomials
with independent columns, their $N$th powers are algebraic multiples of
Laurent monomials in nonzero period entries with independent characters.
A polynomial relation propagates by \cite[Theorem 7.3]{M}, after clearing
negative exponents, to the translated torus. Its image under these
characters is dense in a torus of the full target dimension. This
proves independence of the selected monomials.

The algebraicity of a zero-weight monomial is the classical direction
of the criterion of Koblitz and Ogus \cite[p.~345]{KO}, also recorded
in \cite[Remark~2.2]{Fr}. For the conjectures of Rohrlich and Lang
see \cite[Conjectures~3--4]{Wa}. Waldschmidt \cite[p.~10, n.~2]{Wspec}
credits Deligne with anticipating a deduction from the Grothendieck
period conjecture. We recall a rational distribution argument
for this direction and the rank. Compare \cite{Ku} for universal
distributions and \cite[Remark 11.4]{IV} for the distinction
between multiplicative and polynomial relations.
In the rational vector space $\C^\times/k^\times$ written additively
put $P_0=[\pi]$ and $[x]_\Gamma=[\Gamma(x)]$. The quotient is uniquely
divisible since $k$ and $\C$ are algebraically closed. Take $x\in\Q$ with $0<x<1$. Reflection and Gauss multiplication
\cite[(5.5.3), (5.5.6)]{DLMF} give
\begin{equation}\label{eq:std}
 [x]_\Gamma+[1-x]_\Gamma=P_0,\qquad
 \sum_{j=0}^{p-1}[(x+j)/p]_\Gamma=[x]_\Gamma+\tfrac{p-1}{2}P_0 .
\end{equation}
Here $\sin(\pi x)$ and $p^x$ are algebraic. Use primes $p$ for
which $p$ times the reduced denominator of $x$ divides $N$.
The same identities hold for the columns, by the permutation of
lifts for $u\in U_N$.

The columns span the constants and all odd functions on $U_N$. Indeed
reflection gives containment in their sum. For each odd character of
conductor $f\mid N$, the coefficient of $w_{N/f}$ is a nonzero
multiple of
$\sum_{a\in U_f}a\overline{\chi^*}(a)=-fL(0,\overline{\chi^*})$,
where $\chi^*$ is the primitive character. The identity follows from the formula in terms of Hurwitz zeta
values. Nonvanishing follows from the primitive functional equation
\cite[(25.11.14), (25.15.3), (25.15.5)]{DLMF} and Dirichlet
nonvanishing at one \cite[Theorem 19.16]{Su}.
Translation supplies the whole character space. This gives the rank.

For completeness take the formal vector space on the symbols modulo
\eqref{eq:std}, quotient by $P_0$, and decompose over $\C$ under $U_N$.
Only odd characters survive reflection. The symbols of exact denominator
$d\mid N$ give at most one copy of a character, and none unless $f\mid d$,
by the regular action of $U_d$. When $f\mid d$ and $d>f$, choose
$p\mid d/f$ and write $d=pe$. For $x=a/e$ reduced, the unit lifts
$(a+je)/d$ have equal projection to this character because it factors
through $U_e$. There is at most one nonunit lift and it reduces to
denominator $e$. At least one lift is a unit. Multiplication therefore
puts the entire projected level $d$ in level $e$. Induction leaves at
most one copy at $f$. Restoring $P_0$ gives dimension at most
$1+\varphi(N)/2$, so the formal relations span the rational kernel.
Clearing denominators proves that a zero-weight monomial has a positive
power in $k^\times$, hence lies there itself.

Finally lift a $\Z$-basis of the free lattice $W\Z^{\# b}$ to Laurent
monomials in $b$. They are algebraically independent by the character
argument. Every monomial is an algebraic multiple of a unique Laurent
monomial in these lifts. Distinct weights therefore give linearly
independent monomials, proving all the assertions.
\end{proof}

\subsection{A joint relation test}
For constants $\alpha=(\alpha_i)$ in $\Fa$, let
$A:\Z^t\to\C/\Q\tau$ send $v$ to $\sum_i v_i\alpha_i+\Q\tau$.
Use $E=\operatorname{ecl}(\varnothing)$ as above. Let $\bar W$ denote
the composite of $W$ with the quotient of $\Q^{U_N}$ by the constant
functions. Thus $\bar W$ records the odd parts of the columns.

\begin{thm}[Joint packets]\label{thm:packet}
Assume the hypotheses of Theorem~\ref{thm:rank},
the fixed period orbit bound \cite[Theorem 7.3]{M} for the CM systems
of Proposition~\ref{prop:weights}, and the odd-zeta theorem of \cite{Z}.
Take a list $b$ as above, $l$ distinct odd zeta values of weights
at least three, $p$ real logarithms of distinct primes, and the
exponentials of the $\alpha_i$. Their joint transcendence degree over
$k$ is
\[
                \rk_\Q W+l+p+r_{\Q\tau}(\alpha).
\]
The ideal over $k$ is obtained by grouping monomials with equal Gamma
weight, equal exponents of every zeta and prime logarithm, and equal
images under $A$ of their exponential exponent vectors. Within a
group use the actual algebraic ratios of the monomials.

Over $E$, the Gamma list and the $l$ zeta values have transcendence
degree $\rk_\Q\bar W+l$. Their exponential algebraic dimension over $E$
has the same value. Their polynomial ideal over $E$ is given by the
projected weights and equality of the individual zeta exponents.
\end{thm}
\begin{proof}
The zeta independence over the geometric field proved above survives
adjoining rational Gamma values by \eqref{eq:gamma}. The remaining
calculation uses only the $\Fa$ case of Theorem~\ref{thm:rank}.
First $\Fa\cap\calL=\Q\tau$, since both terms of $\om_{\Fa}(\ell)$
vanish for any element of the intersection. Lift a $\Z$-basis of the
image of $A$ to integral combinations $a_1,\ldots,a_j$ of the
$\alpha_i$. These, together with the prime logarithms, are rationally
independent modulo $\Q\tau$. Indeed a relation would put a rational
combination of the logarithms in $\Fa\cap\calL$. Unique factorization
and reality of the logarithms then force all its coefficients to vanish.

The discrepancies of this tuple over $\Fa$ are the ordinary
differentials of the prime logarithms and the forms
$-d\exp(a_i)/\exp(a_i)$, since $a_i\in\Fa$. Their independence makes
the prime logarithms and these exponentials jointly algebraically
independent over $\Fa$. A combination of the arguments in $\Q\tau$
contributes its actual root of unity. Thus the corresponding Laurent
monomials separate the exponential classes and the exponents of the
prime logarithms. Separating the zeta exponents and Gamma weights
proves the asserted test over $k$.

Adjoining $\pi$ to the Gamma list and then computing rank over
$\acl\,k(\pi)$ gives $\rk_\Q\bar W$. Explicitly a monomial with
constant weight $q\mathbf1$ is an algebraic multiple of $\pi^q$ by
clearing denominators in Proposition~\ref{prop:weights}. Conversely
lift a basis of the projected lattice. These lifts together with
$\pi$ have independent columns before projection. Thus distinct
projected weights are linearly independent over $\acl\,k(\pi)$.
Theorem~\ref{thm:ecl} for $\Fa$ now gives both assertions over $E$.
All the selected Gamma and zeta entries lie in $\Fa$.
For their exponential algebraic dimension, if $S$ is any sublist,
then $\operatorname{ecl}(E\cup S)=\operatorname{ecl}(S)$ by idempotence.
Theorem~\ref{thm:ecl} identifies its intersection with $\Fa$ as
$\acl\, k(\pi,S)$.
\end{proof}

\paragraph{The level-five calculation.}
Set $g=\Gamma(1/5)$, $h'=\Gamma(2/5)$, $s_1=\sin(\pi/5)$ and
$s_2=\sin(2\pi/5)$. Then
\[
 A_5=B_1=g^2/h',\qquad B_5=B_2=s_2g(h')^2/\pi,\qquad
 g^5=\pi A_5^2B_5/s_2 .
\]
Before relabeling, the columns of $A_5,B_5,\pi$ are $(1,1,0,0)$,
$(1,0,1,0)$ and $(1,1,1,1)$. They have rank three. The monomial
change has determinant five in absolute value. Hence $\pi,g,h'$ are
independent over $k$ and $g,h'$ are independent over $\acl\,k(\pi)$.
Taking $\alpha=1$ gives \eqref{eq:sample}.

In particular set
\[
   U=g^5,\qquad V=g^3/\Gamma(3/5)=s_2g^3h'/\pi .
\]
The exponent matrix of $(\pi,U,V)$ in $(\pi,g,h')$ has determinant
$5$. The generated fields have the same algebraic closure, including
after adjoining any given auxiliary family. The test for $e$ is
therefore unchanged if the two Gamma entries are replaced by $U,V$.

There is a precise single test for the first extension by $e$.
Write $\mathcal P=(\pi,g,h',\zeta(3),\zeta(5),\dots)$ and
$B=k(\mathcal P)$. Once the fixed independence of $\mathcal P$
is known,
\[
 (\mathcal P,e)\ \text{is algebraically independent over }k
 \quad\Longleftrightarrow\quad \om_B(1)\ne0 .
\]
Indeed the new entry is transcendental over $B$ exactly when
$de\ne0$ over $B$. Corollary~\ref{cor:single} verifies this test
under its own inputs by finite support, since $\mathcal P\subset\Fa$,
with the tuple here viewed as a set of values. This argument does
not use the absolute discrepancy theorem.

Under the full hypotheses of Theorem~\ref{thm:packet},
\[
 \boxed{\quad \Gamma(1/5),\ \Gamma(2/5),\ \zeta(3),\ \zeta(5),\ldots
       \quad\text{are exponentially algebraically independent over }E.\quad}
\]
For example no term here is obtainable from the others as a coordinate
of a nonsingular system of exponential polynomial equations over $E$.
The number $\pi$ is exponentially algebraic, since
$\exp(2i\pi)=1$ with nonzero derivative. It cannot be included in
this last display.

\begin{cor}[Iteration in both directions]\label{cor:bilateral}
Assume Theorem~\ref{thm:rank}. Let $F$ be either field in that theorem,
$E=\operatorname{ecl}(\varnothing)$ and $K=\acl\, F(E)$.
Take $v_i\in F$ algebraically independent over $E$.
Choose complex numbers $x_{i,j}$ with
\[
   x_{i,0}=v_i,\qquad \exp x_{i,j}=x_{i,j+1}\quad (j\in\Z).
\]
Then all $x_{i,j}$ with $j\ne0$ are jointly algebraically independent over $K$.
Under the hypotheses of Theorem~\ref{thm:packet} we may take $F=\Fa$ and use
$\Gamma(1/5),\Gamma(2/5),\zeta(3),\zeta(5),\ldots$ as the $v_i$.
\end{cor}
\begin{proof}
Every branch choice can be continued, since an entry equal to zero
would force $v_i\in E$ by closure under exponentials and logarithms.
Use finite sublists of $s$ seeds. Corollary~\ref{cor:tower}
gives the rank formula over $K$ modulo $E$.

First prove independence over $K$ at levels $1,\ldots,m$ by induction on $m$.
For $m>0$ the preceding levels $0,\ldots,m-1$ are independent over $E$,
since the seeds are independent over $E$ and lie in $K$. In particular
they are rationally independent modulo $E$. The graph of the exponential
on these $ms$ arguments therefore contributes at least $ms$ to the
transcendence degree over $K$. Only the $ms$ entries at levels $1,\ldots,m$
can contribute.

Now hold $m\ge0$ fixed and add levels $-1,\ldots,-n$ successively.
For $n>0$ use the arguments at levels $-n,\ldots,m-1$. Their exponentials
at levels $1-n,\ldots,m$ are independent over $E$ by induction and the
seed condition. A rational relation among the arguments modulo $E$
would, after clearing denominators and exponentiating, give a nontrivial
monomial in these exponentials belonging to $E^\times$, which is impossible.
The same rank count gives $(m+n)s$ on exactly that many entries outside
level zero. This proves the assertion for all finite sets of levels.
\end{proof}

Compare the disjointness of iterated exponential and logarithmic fields
under Schanuel-type assumptions in \cite{BrE}.

\paragraph{The ideal and its coefficients.}
More explicitly, if $x$ is a list of nonzero generators and the test
identifies the weight classes of exponents, the kernel in the polynomial
ring is generated by
\[
          X^a-x^{a-b}X^b\qquad
                 (a,b\ge0\text{ in the same class}).
\]
Subtract the appropriate multiple of one representative per class.
The kernel lattice is saturated and one must use the actual
coefficients. Relations spanning it only over $\Q$ can leave extraneous
root choices if imposed directly. A lattice basis gives generators in
the Laurent ring, followed by contraction to the polynomial ring.
At level five the ideal for the four Gamma values alone over $k$ is
$(s_1 X_1X_4-s_2 X_2X_3)$, by reflection and irreducibility in height
one. Over $E$ it is $(s_1X_1X_4-\pi,\ s_2X_2X_3-\pi)$.
For the complete level-$N$ formula all numerators are needed in
general. At $N=14$ the unit numerators together with $\pi$ have
rank three, while the full rank is four. For the unit columns the
odd mode induced by the quadratic character modulo seven disappears,
since that character takes value $1$ at $2$.

\subsection{Descent to the functional packet in Paper IV}
On a common branch take $G_m(z)=\gamma_m z^{-m/N}$, as in
\cite[\S11]{IV}. For a packet of these functions over $k(z)$, without a
separate variable for $\pi$, the numerical ideal extends unchanged.
Indeed the coordinate $u=1$ forces equal powers of $z$ at equal weights.
For the converse clear the denominators of a relation and put $t=z^{1/N}$.
Collect powers of $t$ and then use independence of distinct weights in
each coefficient. If $\pi$ occurs as an extra variable, include the
corresponding integral shift in the power of $z$ in each binomial.

Over $E(z)$ two Gamma exponent vectors $a,b$ belong to the same class
precisely when
\[
       \bar W(a-b)=0,\qquad q=\sum_m (a_m-b_m)m/N\in\Z .
\]
Use the coefficient $\gamma^{a-b}z^{-q}$ in the binomial. Indeed the
projected condition puts the ratio of the constants in $E$, and the
congruence gives equality of the powers of $t$ modulo $N$.
Linearly independent projected-weight monomials and the basis
$1,t,\ldots,t^{N-1}$ over $E(z)$ give the converse, equivalently by
collecting powers of $t$ again. At a fixed nonzero algebraic argument
the branch factors themselves are algebraic. Over the field already
containing all the actual Gamma constants the original congruence
presentation of Paper IV applies. Saturation was used for the numerical
weight lattice. The congruence condition over $E(z)$ can give a
nonsaturated lattice. For $N=2$ the equation is $X^2-\pi/z=0$.

\section{What the released comparisons give}\label{sec:prior}

\paragraph{Scope and provenance.}
We work at \href{\oai/lean/docs/382.md}{commit \texttt{0a7d702ba7}
of \texttt{openai/math}}. Our sources are the listed preprints and
the additional Lean material in the release. A challenge list by itself
does not describe all the declarations. Three distinctions are relevant.

\begin{enumerate}
\item \href{\oai/lean/ComparatorChallenges/SchanuelDiscrepancies.lean\#L18-L26}
{The absolute rank statement} and
\href{\lean/Schanuel/Discrepancy.lean\#L44-L80}{its solution}
use $\Omega^1_{\C/\Q}$. The relative problem asks what remains after
quotienting by $d[F]$. Absolute independence alone gives no such
quotient computation. For example, adjoining $e$ to $k(\tau)$ kills
$\om(1)$ while $1$ is independent of $\tau$ over $\Q$.

\item There are substantial \emph{fixed} results. The
\href{\lean/Proofs/CommonPeriodFields.lean\#L437-L446}{assembled
\texttt{MZVOverOne}} specializes
\href{\lean/MixedTate/MZVField.lean\#L31-L37}{\texttt{MZVOver}}
to \href{\lean/MixedTate/OneField.lean\#L18-L35}{the field of
$1$-motive periods}. In particular it includes odd-zeta independence
over that field. The
\href{\lean/Exponential/Fields/EPSpec.lean\#L92-L104}{CM label rules} and
\href{\lean/Exponential/Fields/EPSpec.lean\#L176-L205}{Gamma statements}
are instantiated in
\href{\lean/Proofs/ExponentialPi.lean\#L110-L163}{the exponential
applications} and
\href{\lean/Proofs/ExponentialIndependence.lean\#L193-L201}{the Gamma
label proof}. The convention there is $1-\{um/N\}=w_m(-u)$.
For a nonzero real algebraic exponent $\beta$ the
\href{\lean/Exponential/Fields/EPSpec.lean\#L183-L201}{exceptional-line
implication} by itself leaves a possible dependence involving
$e^\beta$. The fixed
\href{\lean/MixedTate/Joint/Spec.lean\#L64-L90}{joint torsor}
already subtracts a common Kummer part. We do not claim the
fixed-field conclusions or this idea as new.

\item A general formulation for \emph{moving}
comparisons appears in
\href{\lean/IteratedPeriods/JointDifferentials.lean\#L168-L207}
{the joint differential specification}. The proposition
\texttt{JointDifferentialTheorem} depends on a system recipe.
Its generic-point lemma takes a proof of the comparison as an input.
We did not locate a construction for the required families in that
release. The \href{\lean/Proofs/PeriodComparison.lean\#L558-L561}
{assembled comparison for fixed geometric systems} has
\href{\lean/MumfordTate/G/ComparisonTheorem.lean\#L17-L38}
{different inputs and conclusions} from
\href{\lean/IteratedPeriods/FieldDifferentials.lean\#L129-L165}
{the differential comparison of germs}.
\end{enumerate}

\subsection{A specialization of the proposed general comparison}
We give the short deduction that would be available from a
moving comparison. For a finite fixed system as in
Section~\ref{sec:constant},
adjoin $s$ moving Kummer blocks \eqref{eq:kum}. Assume the following
two clauses of the general comparison for the resulting family, restricted
to the algebraic locus of the endpoints. At a generic point the rational
Mumford--Tate group contains the Hodge actions at all nearby points in
one marking. The range of the field discrepancy is its complex Lie
algebra. These are the conclusions in the cited generic-point lemma
when the chart is available, with the identity as the presenting map.
We make these assumptions only for the following implication.

\begin{prop}\label{prop:DPS}
These two clauses for every such chart imply the $\Fo$ case of
Theorem~\ref{thm:rank}. The $\Fa$ case follows on adjoining the fixed
period orbit bound and the constant-system inputs.
\end{prop}
\begin{proof}
Suppose $z_i$ are independent modulo $\calL$. The point $y=\exp z$ is
generic on its irreducible locus over $k$. On a smooth open of that
locus, no nonzero integral monomial in the coordinates $Y_i$ is constant.
Indeed such a constant would belong to $k^\times$. Take a connected
simply connected chart and analytic branches $\ell(y)=z$. The differences
$\ell(p)-\ell(y)$ span $\C^s$ as $p$ varies. Otherwise a constant
complex linear combination of the $dY_i/Y_i$ would vanish on the chart,
hence identically as a rational form on the complexified locus.
Residues on a normal projective model would give a complex dependence
among the columns of the integral valuation matrix. This matrix has
full rational rank by the divisor argument of Proposition~\ref{prop:joint}.

For a Hodge torus element with Tate scalar $a\ne1$, the action in a
Kummer block at $p$ is
\[
       \begin{pmatrix}a&(a-1)\ell_i(p)/\tau\\0&1\end{pmatrix}.
\]
Indeed its type $(0,0)$ line is the path minus $\ell_i(p)/\tau$ times
the loop, by the two-step Hodge filtration. The remaining line has
type $(-1,-1)$. Multiply this simultaneous action by the inverse of
the action of the same element at $y$. The constant blocks cancel and
we get a pure translation by $(a-1)(\ell(p)-\ell(y))/\tau$.
The first clause therefore puts every pure translation in the group.
A closed algebraic subgroup of a vector group in characteristic zero is
linear, or one may simply take the closure of the integer multiples
of each vector.

For a field derivation $\delta$ the
\href{\lean/IteratedPeriods/JointDifferentials.lean\#L69-L75}{specified
discrepancy} on a constant block is $P^{-1}\delta P$. On a path block
it is
\[
  C_i^{-1}\left(\delta C_i+
        \begin{pmatrix}0&-\delta y_i/y_i\\0&0\end{pmatrix}C_i\right)
    =\frac1{\tau}\begin{pmatrix}
        \delta\tau & \delta z_i-\delta y_i/y_i\\0&0
      \end{pmatrix}.
\]
The second clause realizes every pure translation in the Lie algebra.
Thus the upper-right entries are arbitrary with $\delta P=0$. This
is precisely independence of the discrepancies over $k(P)$.
Finite support proves the assertion over $\Fo$ and
Corollary~\ref{cor:intermediate} gives the remaining claim.
\end{proof}

Exactly the same implication would give the full
$F_{\rm KZ}$ rank formula if the two clauses were available for all
the smooth systems of Section~\ref{sec:ordinary} with these moving
paths. There is thus a direct route from the proposed general
comparison to all the relative results. The proof in
Sections~\ref{sec:common}--\ref{sec:mean} uses no such general
comparison. It uses the equality of the two finite losses $c$ and
the mean order estimate.

\paragraph{Earlier work.}
The relative transcendence-degree viewpoint for semi-abelian logarithms
already appears in \cite[Conjectures 4.7 and 4.10]{BPSS}.
Take the split group $A\times\G_m^s$ and one endpoint
$(0,\exp z_1,\ldots,\exp z_s)$. One can use a path in the torus.
The generalized logarithm then has zero abelian entries and ordinary
logarithms $z_i$ in the toric entries, up to periods. The extension
classes and the abelian projection of the endpoint are zero. Thus the
abelian term is zero and the remaining torus is the smallest subtorus
containing a positive power of the endpoint's toric part. Its character
relations are precisely the integer rows $v$ with $vz\in\Q\tau$.
This gives the numerical prediction over the periods of $A$ and $\tau$.
One can take finite products of abelian varieties and use finite support.
The inclusion of all multiple zeta values in $\Fa$ is an additional feature.
See also \cite[Conjecture~2.1]{BW} for the split elliptic setting,
\cite{Be} for $1$-motives and \cite{BrE} for
disjointness of exponential and logarithmic towers. Our rank question
concerns the ordinary exponential over the stated period fields.
For exponential derivations and the characterization of exponential
algebraicity see Kirby \cite{Ki}, including the attribution to Wilkie.
The December 7 EIT note \cite{Note} distinguishes numerical relations and permutations
of CM labels at level five. The connected torus argument uses the
arithmetic orbit in \cite{M} to resolve that obstruction directly.

\paragraph{What has been checked in Lean.}
Our proofs of the moving assertions in this paper are mathematical
arguments. We have carried out separate Lean checks of
Proposition~\ref{prop:ax}, of reductions for the finite-dimensional
count in Lemma~\ref{lem:jets}, and of the passage to finite support
under an explicit mean bound. In the finite count, for example, it
is enough to have some $L>0$ such that for every $d>0$ one can find
a component and point with mean at $n=Ld$ at most $Ld/2$.
Equation~\eqref{eq:mean} with $L>2C_*$ suffices.

The fixed Gamma and odd-zeta checks use the following released results.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Geometric realizations &
\href{\lean/Proofs/PeriodsAndApproximation.lean\#L58-L65}{\texttt{AGp.ExpTheory}},
\href{\lean/Proofs/CommonPeriodFields.lean\#L303-L310}{\texttt{RealizationTheory}}\\
Period fields &
\href{\lean/Proofs/CommonPeriodFields.lean\#L430-L435}{\texttt{MixedTate.OneKummerTheory}},
\href{\lean/Proofs/CommonPeriodFields.lean\#L437-L446}{\texttt{MixedTate.MZVOverOne}}\\
CM and Gamma labels &
\href{\lean/Proofs/ExponentialPi.lean\#L93-L99}{\texttt{EP.Grading}},
\href{\lean/Proofs/ExponentialPi.lean\#L155-L159}{\texttt{EP.Labels}},
\href{\lean/Proofs/ExponentialIndependence.lean\#L197-L201}{\texttt{EP.GammaLabels}}\\
\bottomrule
\end{tabular}
\end{center}
We checked the tower deduction under the stated rank and
regular-system hypotheses. These Lean proofs take upstream results as
parameters. They leave the arithmetic construction, comparison
estimates and interpretation in Section~\ref{sec:bridge} to the written
arguments. The paper is independent of our verification files.

\paragraph{Acknowledgments.}
OpenAI supplied the arithmetic estimates, transverse jets and absolute
rank theorem. Two investigations in our EIT project led to the common
logarithms argument and to the two auxiliary flags and shortest
relation of Section~\ref{sec:kz}. We used OpenAI Codex extensively to develop
and write the proofs, check references and prepare Lean calculations.

\begingroup
\small
\renewcommand{\refname}{References}

\endgroup
\end{document}